\documentclass[a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amscd}
\usepackage[nopatch=footnote]{microtype}
\usepackage{xcolor,enumitem}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\hypersetup{
  colorlinks,
  linkcolor={blue!80!black},
  citecolor={blue!80!black},
  urlcolor={blue!80!black},
  pdftitle={Coarse embeddings and the Bost conjecture},
  pdfauthor={Julian Kranz},
  pdfsubject={Unconditional assembly for groups admitting a coarse embedding into Hilbert space},
  pdfkeywords={Bost conjecture, Baum-Connes conjecture, unconditional completions, coarse embeddings, rapid decay, mapping class groups}
}
\setlist[enumerate,1]{label={(\roman*)}}
\AtBeginEnvironment{thebibliography}{\raggedbottom\Urlmuskip=0mu plus 1mu\relax}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem*{assumption}{Standing assumption}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathcal T}
\newcommand{\J}{\mathcal J}
\newcommand{\B}{\mathcal B}
\newcommand{\ap}{\mathcal F}
\newcommand{\Pol}{\mathcal P}
\newcommand{\id}{\mathrm{id}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\odd}{\mathrm{odd}}
\newcommand{\even}{\mathrm{even}}
\newcommand{\bd}{\partial}
\newcommand{\ve}{\varepsilon}
\newcommand{\ktop}{K^{\mathrm{top}}}
\newcommand{\kk}{\mathrm{KK}}
\newcommand{\ev}{\mathrm e}
\newcommand{\ind}{\operatorname{Ind}}
\newcommand{\bmu}{\mu^{\ell^1}}
\newcommand{\A}{\mathcal A}
\newcommand{\amu}{\mu^{\A}}
\newcommand{\Mod}{\operatorname{Mod}}
\usepackage{array,longtable}
\providecommand{\KeepLine}[3]{}
\makeatletter
\newcommand{\AtDef}[1]{\ifmeasuring@\else
  \Hy@raisedlink{\hypertarget{definition.#1}{}}%
  \protected@write\@auxout{}{\string\newlabel{notation:#1}{{}{\thepage}{}{definition.#1}{}}}%
\fi}
\makeatother

\title[Coarse embeddings and the Bost conjecture]{Coarse embeddings and the Bost conjecture}
\author[Julian Kranz]{Julian Kranz}
\address[Julian Kranz]{Universit\"at M\"unster, Mathematisches Institut, Einsteinstr. 62, 48149 M\"unster, Germany}
\email{julian.kranz@uni-muenster.de}
\urladdr{https://sites.google.com/view/juliankranz/}
\date{}
\begin{document}
\begin{abstract}
We prove the Bost conjecture with trivial coefficients for discrete
groups whose countable subgroups coarsely embed into Hilbert space.
In particular, this holds for every discrete exact group. For finitely
generated groups in this class with rapid decay we deduce the
Baum--Connes conjecture with trivial coefficients for the group
and all its subgroups. This applies in particular to mapping
class groups.

Our argument applies to Lafforgue's assembly map for every
unconditional completion of the group ring. For a countable coarsely embeddable
group \(G\) we construct a compact convex space \(X\) of positive definite
kernels with an a-T-menable \(G\)-action. Following an idea of
Lafforgue, we reduce the problem to Tu's theorem by splitting the
inclusion of the constant functions on \(X\) in \(K\)-theory.
We construct the splitting by assigning to each cycle in the
augmented complex of currents on \(X\) a filling that depends
linearly on the cycle.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

Let \(G\) be a countable discrete group and let \(\underline EG\)
be a classifying space for proper \(G\)-actions. The Baum--Connes
conjecture with trivial coefficients \cite{BC,BCH} asserts that the
assembly map
\[
  \AtDef{i427}\mu_{r,G}\colon K_i^G(\underline EG)\longrightarrow K_i(\AtDef{i22}C_r^*(G))
\]
is an isomorphism for \(i=0,1\). Bost proposed the analogous
conjecture for the Banach algebra \(\ell^1(G)\), see
\cite[Introduction]{Laf}. The two maps fit into the commutative
diagram
\[
 \begin{CD}
 K_i^G(\underline EG) @>{\bmu_{G,\C}}>> K_i(\ell^1(G))\\
 @V{\id}VV @VV{\lambda_*}V\\
 K_i^G(\underline EG) @>{\mu_{r,G}}>> K_i(C_r^*(G)),
 \end{CD}
\]
where the right vertical map is induced by the left regular
representation \(\AtDef{i21}\lambda\) of \(G\) \cite[Proposition~1.7.6]{Laf}.
In view of the counterexamples to surjectivity \cite{OAItrace,YuTrace}
and to injectivity \cite{OAIinj} of the bottom map, it is natural
to ask what happens to the top map for the same groups.

Our starting point is Vincent Lafforgue's work on the Bost and
Baum--Connes conjectures \cite{Laf}. Using his bivariant \(K\)-theory
for Banach algebras, Lafforgue defined an assembly map for every
unconditional completion of \(\C G\) \cite[\S\S1.5--1.7]{Laf}.
Unconditionality means that the norm of an element of \(\C G\)
can only decrease when we decrease the absolute values of its
coefficients (Definition~\ref{def:unconditional}). The completion
for the \(\ell^1\)-norm gives the Bost map.

For groups in his class \(\AtDef{i502}\mathcal C'\), Lafforgue proved that
all these maps are isomorphisms, even with arbitrary
\(G\)-\(C^*\)-algebra coefficients \cite[Theorem~0.0.2]{Laf}.
This includes groups with the Haagerup property, hyperbolic groups
and \(\mathrm{SL}_3(\mathbb Z)\). Our result concerns trivial
coefficients. We use complex topological \(K\)-theory throughout.

\begin{thm}[Unconditional assembly and Bost]\label{thm:main}
Let \(G\) be a countable discrete group admitting a coarse embedding
into Hilbert space and let \(\AtDef{i90}i\in\{0,1\}\).
For every unconditional completion \(\A(G)\), Lafforgue's map
\[
 \amu_{G,\C}\colon
 \ktop_i(G,\C)=K_i^G(\underline EG)\longrightarrow K_i(\A(G))
\]
is an isomorphism. In particular, the Bost assembly map
\[
 \bmu_{G,\C}\colon K_i^G(\underline EG)\longrightarrow K_i(\ell^1(G))
\]
is an isomorphism.
\end{thm}

In a recent preprint Gu \cite[Theorem~1.2 and Corollary~8.8]{Gu}
proposes a proof of the Bost conjecture with coefficients for all
second countable locally compact groups and all discrete groups.
The argument for the \(L^1\)-completion uses a transfer of idempotents
to matrices of small propagation and Bott periodicity. We work with
trivial coefficients and allow arbitrary unconditional completions.
This will be important for the application to reduced assembly.

We equip countable groups with proper left-invariant metrics.
Every countable exact group admits a coarse embedding into Hilbert
space \cite{Ozawa,HR,Yu}. Osajda constructed finitely generated
nonexact groups admitting such an embedding \cite[Theorem~2]{Os}.

The comparison map
\(K_i(\ell^1(G))\to K_i(C_r^*(G))\) is split injective for every
\(G\) as in Theorem~\ref{thm:main}. Indeed, by the first diagram
it is the composite of \((\bmu_{G,\C})^{-1}\) and \(\mu_{r,G}\),
and the latter is split injective by Skandalis, Tu and Yu
\cite[Theorem~6.1 and the end of its proof]{STY}.

The main step in our proof is inspired by Lafforgue's argument
for hyperbolic groups in \cite[Theorems~1.7.13 and~2.2.3]{Laf}.
Lafforgue constructs a compact space \(\AtDef{i503}Y\) with an amenable
\(G\)-action. For each \(\AtDef{i504}s>0\) he obtains a class from \(C(Y)\)
to \(\C\) in equivariant Banach \(KK\)-theory, where the action of
\(g\) is allowed to have norm at most \(\exp(s|g|)\) for the word
length \(|g|\). The restriction of this class along \(\C\to C(Y)\)
is the class of the trivial representation. By descent and passage to the limit as
\(s\to0\), he deduces that the inclusion of constants induces an
injection from \(K_i(\A(G))\) to \(K_i(\A(G,C(Y)))\).

We combine this idea with the work of Higson \cite[\S3]{Higson}
and Skandalis, Tu and Yu \cite[\S6]{STY}. We use a compact convex
\(G\)-space \(X\) for which \(G\ltimes X\) is a-T-menable. Our
aim is to split the inclusion of constants on \(K\)-theory
directly for the given completion. We write \(\A(G,C(X))\)
for the completion of the algebraic crossed product in the norm
obtained by applying \(\|\cdot\|_{\A}\) to the family of uniform
norms of the coefficients. Recall that the transformation groupoid
\(G\ltimes X\) is a-T-menable if it admits a continuous proper
function of negative type, see Section~\ref{sec:assembly}.

\begin{prop}[Transfer]\label{prop:transfer}
For every countable discrete group \(G\) coarsely embeddable in
Hilbert space there is a nonempty compact metrizable convex set \(X\)
with a continuous affine \(G\)-action such that \(G\ltimes X\) is
a-T-menable and, for every unconditional completion \(\A(G)\) and \(i=0,1\), the inclusion of constants
\(j\colon\A(G)\to\A(G,C(X))\) admits a left inverse on \(K\)-theory.
More precisely, there is a homomorphism
\[
 \AtDef{i138}\Theta\colon K_i(\A(G,C(X)))\longrightarrow K_i(\A(G)),
 \qquad \Theta\circ j_*=\AtDef{i13}\id_{K_i(\A(G))}.
\]
\end{prop}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:transfer}]
Let \(X\) be as in Proposition~\ref{prop:transfer}. By naturality
of Lafforgue's assembly map \cite[Proposition~1.7.4]{Laf} we have
a commutative diagram
\begin{equation}\label{eq:assembly}
 \begin{CD}
 \ktop_i(G,\C) @>{\amu_{G,\C}}>> K_i(\A(G))\\
 @V{c_*}V{\cong}V @VV{j_*}V\\
 \ktop_i(G,C(X)) @>{\amu_{G,C(X)}}>{\cong}> K_i(\A(G,C(X))).
 \end{CD}
\end{equation}
Here \(\AtDef{i135}c_*\) is induced by the inclusion of constants.
For each finite subgroup \(\AtDef{i132}F\leq G\), averaging any \(x\in X\)
gives an \(F\)-fixed point \(\AtDef{i133}x_F=|F|^{-1}\sum_{h\in F}hx\).
The \(F\)-equivariant contraction
\(\AtDef{i134}(u,y)\mapsto(1-u)y+ux_F\) of \(X\) to \(x_F\)
shows that \(c_*\) is an isomorphism by \cite[Proposition~3.7]{Higson}.
Since \(G\ltimes X\) is a-T-menable, the bottom arrow is an
isomorphism by Tu's theorem and Lafforgue's result for proper
coefficients, as recalled in Section~\ref{sec:assembly}.

It follows that \(j_*\amu_{G,\C}\) is an isomorphism. As \(j_*\)
is injective by Proposition~\ref{prop:transfer}, both factors are
isomorphisms and
\[
  \AtDef{i426}(\amu_{G,\C})^{-1}=c_*^{-1}(\amu_{G,C(X)})^{-1}j_* .
\]
Taking \(\A(G)=\ell^1(G)\) proves the assertion about the Bost map.
\end{proof}

\subsection*{Applications}
Lafforgue observed that for groups with rapid decay one can use
an unconditional completion to compute the \(K\)-theory of the
reduced group \(C^*\)-algebra \cite[pp.~8--9]{Laf}. Applying his
argument to Theorem~\ref{thm:main} gives the following corollary.

\begin{cor}[Reduced assembly]\label{cor:rd}
Let \(G\) be a finitely generated group that coarsely embeds into
Hilbert space and has rapid decay (Definition~\ref{def:rd}).
For every subgroup \(H\leq G\) and \(i=0,1\), the reduced
Baum--Connes map with trivial coefficients
\[
 \mu_{r,H}\colon K_i^H(\underline EH)\longrightarrow K_i(C_r^*(H))
\]
and the comparison map \(K_i(\ell^1(H))\to K_i(C_r^*(H))\)
are isomorphisms.
\end{cor}

Our main application to the reduced assembly map concerns mapping
class groups. For \(\AtDef{i428}g,n\in\N_0\) let \(\Sigma_{g,n}\) denote a
closed connected oriented surface of genus \(g\) with \(n\) points
removed. We write \(\AtDef{i429}\Mod(\Sigma_{g,n})\) for its group of isotopy
classes of orientation preserving homeomorphisms, allowing
permutations of the punctures. These groups are exact by
Hamenst\"adt and Kida \cite{Ham,Kida} and have rapid decay by
Behrstock and Minsky \cite[Theorem~1.1]{BM}, with the corrections
of Sapir \cite[\S3.1]{Sap}. The split injectivity
of the reduced assembly map therefore follows from
\cite{Ozawa,Higson}. It is surjectivity that is at issue here,
see \cite[\S1]{Cha} and \cite[\S2.2]{BIRS}.

\begin{cor}[Mapping class groups]\label{cor:mcg}
Let \(g\geq3\), \(n\geq0\), and let \(G=\Mod(\Sigma_{g,n})\) or
any subgroup of this group. Then
\[
 \mu_{r,G}\colon K_i^G(\underline EG)\xrightarrow{\ \cong\ }K_i(C_r^*(G)),
 \qquad i=0,1 .
\]
\end{cor}

Our second application concerns the counterexamples to Baum--Connes
\cite{OAItrace,YuTrace,OAIinj}. The groups in these examples are
directed colimits of countable exact groups. For this application
we assume that the analytic Bost map agrees with the Davis--L\"uck
assembly map for the \(\ell^1\)-completion. Under this assumption
we can apply Theorem~\ref{thm:main} at each stage and pass to the
colimit by \cite[Theorem~0.8(i)]{BEL}, even when the structure maps
are not injective. For the resulting Bost isomorphisms and their
consequences for the comparison map see
Corollary~\ref{cor:counter} and Remark~\ref{rem:comparison}.

\subsection*{Outline of the proof of Proposition~\ref{prop:transfer}}
If \(X\) had a \(G\)-fixed point, evaluation at this point would
give a left inverse of \(j\) already at the level of Banach algebras.
However, restricting a proper function of negative type on
\(G\ltimes X\) to such a point would imply that \(G\) itself has
the Haagerup property. We replace evaluation by a complex of
currents on \(X\) whose only homology is the trivial representation
in degree zero.

The computation of \(\Theta j_*\) has a precedent in the controlled
transfers for the Farrell--Jones conjecture. In algebraic \(K_1\)
Bartels, Farrell, Jones and Reich \cite[Proposition~12.3(iii)]{BFJR}
show that transfer followed by projection multiplies by the Euler
characteristic of the fibre when the monodromy is homotopically
trivial. In higher algebraic \(K\)-theory Bartels and Reich
\cite[Proposition~5.9 and Corollary~5.10]{BR} compute the composite
in terms of the integral homology groups of the fibre with their
monodromy actions. It acts by the alternating sum of their classes
in the Swan ring, the Grothendieck group of representations of the
fundamental group of the base on finitely generated abelian groups
\cite[\S8.3, Proposition~8.3]{BR}. For a contractible fibre only the class of the
trivial module remains, so the composite is the identity.

Here \(j\) is induced by pullback along the projection of \(X\)
to a point. The map in the other direction, \(\Theta\), is an
index map. How can we recover the trivial representation when
\(X\) has no fixed point?

A useful observation in the controlled transfer argument is that
the augmentation of singular chains is equivariant, although a
chain homotopy inverse obtained by choosing a point need not be.
See Bartels and Reich \cite[Remark~5.14]{BR} and Bartels, L\"uck
and Reich \cite[proof of Lemma~6.16]{BLR}. In Lafforgue's
construction on the Rips complex the boundary is equivariant and
the translates of a contracting homotopy differ from it by compact
operators. Removing the augmentation term gives a representative
of the unit in Banach \(KK\)-theory
\cite[Proposition~2.3.3 and Corollary~2.3.4]{Laf}.

We use a point \(b\in X\) to choose a filling for each cycle.
Translating the filling of \(z\) and filling the translate of \(z\)
give two currents with the same boundary. Their difference is
therefore a cycle. We show that the map taking \(z\) to this
difference is a norm limit of finite-rank operators on the space
of cycles. This allows us to pair cycles with their fillings in
opposite parities. Only the action on homology in degree zero
then contributes to \(\Theta j_*\).

Skandalis, Tu and Yu \cite[\S6.2]{STY} construct a compact space
with an a-T-menable action. To work with currents we also need
a calculus of differential forms on \(X\). A second difficulty
is that multiplication by a function on \(X\) need not commute
with the boundary of currents, even modulo compact operators.
We explain how the choice of \(X\) enters both problems.

\smallskip
\noindent\emph{The choice of \(X\).}
In Section~\ref{sec:space} we take for \(X\) a space of sequences
of positive definite kernels on \(G\). For the \(i\)-th kernel we
require that its entries be close to one at distances at most \(i\)
and at most \(1/2\) at sufficiently large distances. The sum of one
minus these kernels gives a proper function of negative type on
\(G\ltimes X\). Coarse embeddability supplies a sequence of kernels
with these properties. To obtain our reference point \(b\in X\),
we take a convex combination of each of these kernels with the
diagonal kernel and the constant kernel \(1\).

The off-diagonal entries generate a dense algebra \(\Pol\) of
polynomials in \(C(X)\). To differentiate these polynomials we
need the finite coordinate projections of \(X\) to have nonempty
interior. We prove a little more. If we bound the index of the
kernel and the distance between its arguments, we can vary all
the corresponding off-diagonal entries of \(b\) independently by
a fixed amount. This amount is independent of the number of entries
and is unchanged by translation.
We use these perturbations both to regularize currents and to
bound derivatives of polynomials independently of the number of
variables. For the regularization in Section~\ref{sec:smoothing}
we interpolate between two kernels as in the partition of unity
argument of Dadarlat and Guentner \cite[Theorem~3.2]{DG}. We
then contract towards \(b\) and average the resulting maps over
small translations in finitely many coordinates.

\smallskip
\noindent\emph{The complex of currents.}
Lafforgue realizes the class for hyperbolic groups on a weighted
complex of simplicial chains of a Rips complex \cite[\S\S2.3--2.4]{Laf}.
In the Riemannian case of \cite[Theorem~0.0.2]{Laf}, he uses
the de Rham complex with a weighted graph norm and combines a local
parametrix with contraction along geodesics
\cite[\S\S3.3--3.4]{Laf}, see also \cite[pp.~801--802]{LafICM}.
We use the boundary on currents on \(X\) and construct fillings of
cycles by means of de Rham's regularization of currents
\cite[Chapter~III]{deRham} and the homotopy formula
\cite[Chapter~6, (2.32)]{SimonGMT}.

We first define differential forms on finite coordinate projections
of \(X\). We complete the spaces of forms in norms specified in
Section~\ref{sec:norms} and take their duals to obtain spaces
\(M_k\) of currents. We refer to the dual norm as the mass norm.

Since there is no bound on the degree \(k\), we have to choose
the norms in all degrees simultaneously. They are defined using
Hilbert space exterior norms weighted by finitely supported
probability measures on the set of coordinates. A factor
\(\sqrt{k!}\) makes contraction by a fixed coordinate covector
bounded uniformly in \(k\). Exterior multiplication by a bounded
vector then has norm of order at most \(\sqrt{k+1}\). We also
arrange that translation by \(g\in G\) has norm at most
\(\exp(2\sqrt{|g|})\) in every degree, where \(|\cdot|\) is a
proper length on \(G\).

Write \(Z_k\) for the space of cycles, taking the kernel of the
augmentation in degree zero. In Section~\ref{sec:fill} we construct
compact operators \(H_k\colon M_k\to M_{k+1}\) such that
\[
  \bd H_k z=z\quad(z\in Z_k),\qquad
  \|H_k\|\leq 3\ev^2/\sqrt{k+1}.
\]
The usual straight line homotopy from \(b\) to the identity
suggests the estimate. At time \(t\) its derivative in the spatial
variables is multiplication by \(t\). On \(k\)-vectors this gives
the factor \(t^k\). Integrating gives \(1/(k+1)\), which compensates
for the factor \(\sqrt{k+1}\) from exterior multiplication.
To obtain compactness, we first join \(b\) to a regularized map
and then join successive regularizations. Lafforgue also sums
homotopies between successive chain maps in his proof of the
Baum--Connes conjecture with coefficients for hyperbolic groups
\cite[\S3.3, pp.~36--39]{LafHyp}. On the Rips complex his sum is
finite on each simplex. Here we choose the regularizations so close
to the identity in the weighted norm that the series of homotopy
operators converges in operator norm.
For each homotopy a change of variables at both endpoints reduces
the compactness estimate to continuity of translations in \(L^1\).

\smallskip
\noindent\emph{The transfer.}
Let \(N_k\subset M_k\) be the domain of the boundary with the graph
norm. Put \(N=\bigoplus_{k\ge0}^{\ell^1}N_k\) and
\(Z=\bigoplus_{k\ge0}^{\ell^1}Z_k\). Write \(sZ\) for \(Z\) with
degrees increased by one. The fillings \(H_k\) give an isomorphism
\[
 Z\AtDef{i8}\oplus\C\oplus sZ\longrightarrow N,\qquad
 (z,\alpha,sy)\longmapsto z+\alpha\delta_b+Hy,
\]
where \(\delta_b\) is evaluation at \(b\) and \(H\) is the direct
sum of the \(H_k\). These operators are compact for the mass norm
on the target. For the graph norm their restrictions to \(Z_k\) are
bounded below, since \(\bd H_kz=z\). This is why we use the mass
norm for the approximation arguments in Section~\ref{sec:blocks}.

Let \(Q\colon N\to Z\) be the projection onto the first summand.
The boundary sends \(Hz\) to \(z\) for \(z\in Z\), whereas
\(HQ\) sends \(z\) to \(Hz\). Their sum \(D=\bd+HQ\) interchanges
each cycle and its filling and annihilates \(\delta_b\).
Since \(H\) raises degree by one, the even and odd parts of \(N\)
split as
\[
 V=N_{\even}=Z_{\even}\oplus\C\oplus sZ_{\odd},
 \qquad N_{\odd}=Z_{\odd}\oplus sZ_{\even}.
\]
Here \(Z_{\even}\) and \(Z_{\odd}\) are the even and odd parts
of \(Z\). As in Definition~\ref{def:parity}, we denote the
restrictions of \(D\) by
\[
 D_{\even}\colon V\longrightarrow N_{\odd},\qquad
 D_{\odd}\colon N_{\odd}\longrightarrow V .
\]
The only unpaired summand is \(\C\delta_b\) in even degree.
Writing \(e_0\) for the projection of \(V\) onto this line, we get
\[
 D_{\even}D_{\odd}=1_{N_{\odd}},\qquad D_{\odd}D_{\even}=1_V-e_0 .
\]
Thus \(D_{\even}\) is Fredholm of index one and its right inverse
\(D_{\odd}\) identifies \(N_{\odd}\) with \(\AtDef{i14}\ker e_0\).
For a parity-preserving bounded operator \(T\) on \(N\), let
\(T_{\even}\) and \(T_{\odd}\) be its restrictions to \(V\)
and \(N_{\odd}\), respectively. On \(V\) we compare
\[
 p(T)=T_{\even},\qquad q(T)=D_{\odd}T_{\odd}D_{\even}.
\]
The second acts by zero on \(\C\delta_b\).

For a Banach space \(W\) write \(\ap(W)\) for the norm closure
of the finite-rank operators on \(W\). We would like \(fU_g\)
to commute with \(D\) modulo \(\ap(N)\). On the Rips complex
Lafforgue chooses an algebra of functions whose multiplication
operators commute with the boundary modulo compact operators
\cite[\S2.4]{Laf}. Here even
\([\bd,x_j]\) fails to be compact on cycles
(Lemma~\ref{lem:noncompact}).

We therefore treat the two summands of \(D\) separately.
In Definition~\ref{def:triangular} we let \(\T\) consist of the
parity-preserving operators on \(N\)
which commute with \(HQ\) modulo \(\ap(N)\), and let \(\T_0\)
consist of those which in addition commute with \(\bd\) modulo
\(\ap(N)\). We show that \(fU_g\in\T\) for every \(f\in\Pol\)
and \(g\in G\), and that \(U_g\in\T_0\). On \(\T_0\) the
difference \(p(T)-q(T)\) is approximable.

To pass to \(\T_0\) on \(K\)-theory, consider the homomorphism
\[
 \Phi\colon\Pol\rtimes_{\mathrm{alg}}G\longrightarrow\A(G,\T),
 \qquad f u_g\longmapsto(fU_g)u_g .
\]
Here \(G\) acts trivially on \(\T\) and multiplicativity follows
from \(U_g f U_g^{-1}=g\cdot f\). Since the estimate for \(\Phi\)
involves derivatives, we take the closure \(\widetilde\A(G,C(X))\)
of its graph. The coordinate projections and the inclusion \(\iota\) give
\[
 \A(G,C(X))\xleftarrow{\ \pi\ }\widetilde\A(G,C(X))
 \xrightarrow{\ \widetilde\Phi\ }\A(G,\T)
 \xleftarrow{\ \iota\ }\A(G,\T_0).
\]
Both \(\pi\) and \(\iota\) induce isomorphisms on \(K\)-theory.
For \(\pi\) we follow Lafforgue \cite[Lemma~1.7.2]{Laf} and
compare spectral radii on matrices over the dense subalgebra.
We apply Markov's inequality to each coefficient of the \emph{power}
of a matrix, after summing all terms contributing to that coefficient.
The degree and the positions of the variables grow at most linearly
in the exponent, while the radius of the box about \(b\) stays fixed.
The resulting polynomial bound and the subexponential bound on
translations give equality of spectral radii. Nica's density theorem
\cite{Nica} now applies.

For \(\iota\) we divide out the common ideal of families with
approximable coefficients. Only lower triangular matrices with equal
diagonal entries remain. Scaling the lower left entry to zero
retracts the quotient onto the one for \(\T_0\). Now apply the
six-term exact sequences.

Applying \(p\) and \(q\) coefficientwise gives a quasihomomorphism
\[
 p,q\colon\A(G,\T_0)\rightrightarrows\A(G,\B(V))
 \qquad\text{modulo } J_V=\A(G,\ap(V)).
\]
Cuntz's construction \cite{Cuntz,CuntzKK}, in the Banach algebra
form of Paravicini \cite[\S2.2]{ParKK}, gives a difference map
\[
 K_i(p,q)\colon K_i(\A(G,\T_0))\longrightarrow K_i(J_V)
 \qquad(i=0,1).
\]
To see the sign, let \(\AtDef{i354}R_V\) be the algebra of pairs in
\(\A(G,\B(V))^2\) agreeing modulo \(J_V\). The second projection
is split by the diagonal, so the inclusion
\(\AtDef{i358}i_V\colon J_V\to R_V,\ v\mapsto(v,0)\), is injective
on \(K\)-theory. For a matrix idempotent \(\AtDef{i514}P\) over
\(\A(G,\T_0)\) we have in \(K_0(R_V)\)
\[
 (i_V)_*K_0(p,q)[P]=[(p(P),q(P))]-[(q(P),q(P))].
\]
This difference is the relative index of
\(P_{\odd}D_{\even}P_{\even}\) from the even to the odd range
of \(P\), with \(D_{\even}\) acting coefficientwise. Identifying
the odd range with the range of \(q(P)\) by \(D_{\odd}\) turns
this compression into \(q(P)p(P)\). Since \(p(P)\)
and \(q(P)\) agree modulo matrices over \(J_V\), the reverse product
\(p(P)q(P)\) is an inverse modulo the same ideal.

By Morita invariance the corner
\(\kappa\colon\A(G)\to J_V\), \(u_g\mapsto e_0u_g\),
induces an isomorphism on \(K\)-theory (Lemma~\ref{lem:corner}).
The transfer is the composite
\[
 \Theta=(\kappa_*)^{-1}\circ
 \underbrace{K_i(p,q)\circ(\iota_*)^{-1}}_{\ind}
 \circ\widetilde\Phi_*\circ(\pi_*)^{-1}.
\]
For constant coefficients we can deform the upper triangular action
\(U_g\) to its diagonal \((U_g|_Z,1,U_g|_Z)\) by the homotopy of
Skandalis \cite[Lemma~4]{Sk}, used by Lafforgue in
\cite[Proposition~1.4.2]{Laf}. The two copies of \(Z\) cancel and
the even scalar line contributes \(\kappa_*\). Thus \(\Theta j_*=\id\).

Section~\ref{sec:assembly} contains the preliminaries.
We prove Proposition~\ref{prop:transfer} in
Sections~\ref{sec:space}--\ref{sec:finish} and discuss rapid decay
and applications to reduced assembly in
Sections~\ref{sec:compare} and~\ref{sec:examples}.
Section~\ref{sec:colim} treats the counterexamples to Baum--Connes
under the identification assumption stated there.
Section~\ref{sec:unions} treats discrete groups of arbitrary
cardinality.

\subsection*{Acknowledgements}
I thank Arthur Bartels for helpful discussions and Joachim Cuntz
and Timo Siebenand for the questions that motivated me to work on
this problem.

This work was supported by the Deutsche Forschungsgemeinschaft
(DFG, German Research Foundation) under Germany's Excellence
Strategy EXC 2044/2-390685587, Mathematics M{\"u}nster: Dynamics--Geometry--Structure,
and by the SFB 1442 of the DFG.

\subsection*{Declaration of AI usage}
The author has generated the proof of the main theorem and the \LaTeX{} write-up using generative AI. He subsequently engaged with the AI system to iteratively improve his own understanding of the proof, improve the quality of exposition, generalize the main results, add relevant examples, simplify the arguments, identify and attribute the historical precursors of the main ideas, and check the mathematical arguments for correctness. 
This preprint is not intended for publication but serves to document
the author's ongoing work towards understanding the Bost conjecture.
The author intends to prepare a human-written exposition of this work
in due course.

\section{Preliminaries}\label{sec:assembly}

Throughout the paper \(\AtDef{i1}G\) denotes a countable discrete group
with identity \(\AtDef{i2}1_G\), except in Section~\ref{sec:unions}.
We write \(\AtDef{i4}\N=\{1,2,\ldots\}\), \(\N_0=\N\cup\{0\}\) and
\(\AtDef{i3}\ev=\exp(1)\). Banach spaces are complex unless otherwise
specified. We denote the continuous dual of \(\AtDef{i15}V\) by \(V^*\)
and the bounded operators from \(V\) to \(W\) by \(\AtDef{i16}\B(V,W)\),
with \(\AtDef{i17}\B(V)=\B(V,V)\).

\subsection{Unconditional completions}
We write the elements of the group ring \(\AtDef{i18}\C G\) as
\(\AtDef{i25}a=\sum_{g\in G}a_gu_g\), where only finitely many
\(a_g\in\C\) are nonzero. The basis elements \(\AtDef{i19}u_g\)
satisfy \(u_gu_h=u_{gh}\) for \(g,h\in G\).

\begin{defn}[{\cite[\S1.5]{Laf}}]\label{def:unconditional}
An \emph{unconditional completion} \(\AtDef{i28}\A(G)\) of \(\C G\)
is the completion of \(\C G\) for a norm \(\AtDef{i27}\|\cdot\|_{\A}\)
satisfying the following two conditions for all \(a,b\in\C G\).
\[
 \begin{aligned}
 \|ab\|_{\A}&\leq\|a\|_{\A}\|b\|_{\A},\\
 \|a\|_{\A}&\leq\|b\|_{\A}
       &&\text{if } |a_g|\leq|b_g|\text{ for every }g\in G .
 \end{aligned}
\]
\end{defn}

Fix such a completion. We do not require the involution to be isometric.

For a Banach space \(\AtDef{i34}D\), let \(\AtDef{i37}\A(G,D)\) be the
completion of the finitely supported families
\(\AtDef{i35}a=(a_g)_{g\in G}\in C_c(G,D)\) in the norm
\begin{equation}\label{eq:unorm}
 \AtDef{i36}\|a\|_{\A(G,D)}
 =\left\|\sum_{g\in G}\|a_g\|_D u_g\right\|_{\A}.
\end{equation}
If \(G\) acts on a Banach algebra \(D\) by isometric automorphisms
\(\AtDef{i38}d\mapsto g\cdot d\), the convolution product
\[
 \AtDef{i39}(ab)_t=\sum_{g\in G} a_g(g\cdot b_{g^{-1}t})
\]
makes \(\A(G,D)\) a Banach algebra
\cite[Proposition~1.5.1 and Definition~1.5.3]{Laf}.
We have \(\A(G,\C)=\A(G)\). In particular, for the norm
\(\AtDef{i42}\|a\|_1=\sum_{g\in G}|a_g|\) on \(\C G\) we obtain
\(\AtDef{i43}\ell^1(G)\) and \(\AtDef{i44}\ell^1(G,D)\).

We will use two consequences of unconditionality.
First, truncation \(\AtDef{i40}P_F\) to a finite set \(F\subset G\)
and \(1-P_F\) are contractions. Hence \(P_Fa\to a\) by density
and the coefficients determine \(a\), with
\begin{equation}\label{eq:coeff}
 \|a_g\|_D\,\|u_g\|_{\A}=\|P_{\{g\}}a\|_{\A(G,D)}
                         \leq\|a\|_{\A(G,D)} .
\end{equation}
Second, every bounded linear map \(\AtDef{i41}T\colon D\to D'\) acts
coefficientwise with norm at most \(\|T\|\) by \eqref{eq:unorm}.
A closed subspace gives an isometric inclusion whose image consists
of the families with coefficients in that subspace, by truncation.
For a closed invariant ideal \(J\subset D\) we have
\begin{equation}\label{eq:quotient}
 \AtDef{i515}\A(G,D)/\A(G,J)\ \cong\ \A(G,D/J)
\end{equation}
isometrically. Indeed, the coefficientwise quotient map has kernel
\(\A(G,J)\). For a finite family in \(D/J\) choose lifts of the
nonzero coefficients with norms at most \(1+\epsilon\) times
their quotient norms. By \eqref{eq:unorm} the same estimate holds
for the family. Letting \(\epsilon\) tend to zero gives the isometry
on a dense subspace and hence the assertion.

For a compact \(G\)-space \(\AtDef{i45}X\) we use the action
\(\AtDef{i46}(g\cdot f)(x)=f(g^{-1}x)\) on \(C(X)\), equipped with
the uniform norm \(\AtDef{i6}\|\cdot\|_\infty\).
Writing \(\AtDef{i47}1_X\) for the constant function one, the
inclusion \(\AtDef{i48}z\mapsto z1_X\) induces
\begin{equation}\label{eq:j}
 \AtDef{i49}j\colon\A(G)\longrightarrow\A(G,C(X)),\qquad
             \sum_{g\in G} a_gu_g\longmapsto\sum_{g\in G} a_g1_Xu_g .
\end{equation}
All operator algebras used as coefficients in
Sections~\ref{sec:index} and~\ref{sec:finish} carry the trivial action.

\subsection{Coarse embeddings and a-T-menability}\label{sec:inc}
Fix a proper integer-valued length \(\AtDef{i51}|\cdot|\) on \(G\),
so \(\AtDef{i52}d(t,r)=|t^{-1}r|\) is a left-invariant metric with
finite balls \(\AtDef{i53}B_G(R)=\{t\in G\mid |t|\leq R\}\).
One can take the weighted word length assigning cost \(n\) to the
\(n\)-th nonidentity element and its inverse
\cite[before Proposition~2.3]{DGExt}.
Any two such metrics are coarsely equivalent via the identity,
since each length is bounded on balls for the other.

We use the kernel characterization of coarse embeddability
\cite[Proposition~3, p.~252]{GHW}. Recall that a real symmetric
kernel is positive definite if all its finite principal matrices
are positive semidefinite. Then \(G\) coarsely embeds into Hilbert
space if and only if there are positive definite kernels
\(\AtDef{i55}h_n\colon G\times G\to[0,1]\), \(n\in\N\), with
\(h_n(t,t)=1\) for \(t\in G\), such that
\begin{equation}\label{eq:coarse}
 \begin{aligned}
 \AtDef{i56}\lim_{n\to\infty}\ \sup_{\substack{t,r\in G\\ d(t,r)\leq R}}
       (1-h_n(t,r))&=0 &&\text{for every }R>0,\\
 \AtDef{i57}\lim_{R\to\infty}\ \sup_{\substack{t,r\in G\\ d(t,r)\geq R}}
       h_n(t,r)&=0 &&\text{for every }n\in\N .
 \end{aligned}
\end{equation}
We take the supremum of the empty set to be zero. To pass from
the formulation in \cite{GHW} to \eqref{eq:coarse}, take the
finite sets \(B_G(n)\) and the errors \(1/n\). Squaring the
entries of the resulting real kernels preserves positive
definiteness \cite[Proposition~C.1.6(iv)]{BHV} and gives values
in \([0,1]\). Conversely, every finite subset of \(G\) is contained
in some \(B_G(R)\).

These conditions pass to subgroups by restriction. For a product of
two groups with the sum metric, take the product of the two kernels
at each \(n\). It is positive definite and satisfies the first limit
in \eqref{eq:coarse} since each factor does. For the second limit
observe that one of the two distances is at least half the sum.

For countable discrete groups, exactness is equivalent to property~A
\cite{Ozawa,HR} and implies coarse embeddability into Hilbert space
\cite{Yu}, see also \cite[Theorem~2.7]{DGExt}.

For a nonempty compact Hausdorff \(G\)-space \(X\), we use the transformation
groupoid \(\AtDef{i58}G\ltimes X\) with arrow \((g,x)\) from \(x\) to \(gx\),
product \((\AtDef{i59}h,gx)(g,x)=(hg,x)\) and inverse
\((g,x)^{-1}=(g^{-1},gx)\). It is \emph{a-T-menable}, or has the
\emph{Haagerup property}, if there exists a continuous proper
function \(\AtDef{i60}\psi\colon G\times X\to[0,\infty)\) of negative type.
With our convention this means \(\psi(1_G,x)=0\),
\(\psi(g,x)=\psi(g^{-1},gx)\), and
\begin{equation}\label{eq:neg}
 \AtDef{i61}\sum_{i,j=1}^m c_i c_j\,
       \psi(g_i^{-1}g_j,g_j^{-1}x)\leq0
\end{equation}
for \(\AtDef{i62}m\geq1\), \(x\in X\), \(g_1,\ldots,g_m\in G\) and
\(\AtDef{i63}c_1,\ldots,c_m\in\R\) with \(\sum_{i=1}^m c_i=0\).
Indeed the arrows \((g_i,g_i^{-1}x)\) have common range \(x\).
Properness means that all sublevel sets are compact. Here this is
equivalent to \(\inf_{x\in X}\psi(g,x)\to\infty\) as \(g\) leaves
finite sets, since \(X\) is compact.

By Skandalis, Tu and Yu \cite[Proposition~6.5]{STY},
coarse embeddability of \(G\) is equivalent to a-T-menability of
the action of \(G\) on its Stone--\v{C}ech compactification
\(\AtDef{i524}\beta G\). We use left translations, which correspond
to right translations under inversion. To see how to obtain the
kernels in \eqref{eq:coarse} from this action, let \(\psi\) be as
above for \(X=\beta G\) and put
\[
 h_n(t,r)=\exp\bigl(-\psi(t^{-1}r,r^{-1})/n\bigr)
 \qquad(t,r\in G,\ n\in\N).
\]
Here \(r^{-1}\) denotes a point of \(G\subset\beta G\).
Taking \(x=1_G\) in \eqref{eq:neg} shows that
\((t,r)\mapsto\psi(t^{-1}r,r^{-1})\) is of negative type.
Thus \(h_n\) is positive definite by Schoenberg's theorem
\cite[Theorem~C.3.2]{BHV}. The first limit in \eqref{eq:coarse}
follows from boundedness of \(\psi\) on \(B_G(R)\times\beta G\)
and the second from properness.

\subsection{Assembly with coefficients}
We use topological \(K\)-theory \(\AtDef{i91}K_0(D)\), \(\AtDef{i92}K_1(D)\)
for Banach algebras, with external unitization for nonunital
homomorphisms \cite[\S\S3--5, 8--9]{Blackadar}. A bounded
homomorphism \(\varphi\) induces a map \(\AtDef{i9}\varphi_*\).
On \(\AtDef{i95}M_l(D)\) we use the norm
\(\AtDef{i96}\sum_{i,j=1}^l\|a_{ij}\|_D\).
For a separable \(G\)-\(C^*\)-algebra \(\AtDef{i102}D\) we write
\[
 \AtDef{i103}\ktop_i(G,D)=
 \AtDef{i104}\varinjlim_{Y\subset\underline EG}\AtDef{i108}\kk_i^G(\AtDef{i106}C_0(Y),D),
 \qquad \AtDef{i107}K_i^G(\underline EG)=\ktop_i(G,\C),
\]
where \(\AtDef{i105}Y\) runs through the closed \(G\)-compact invariant
subspaces of a locally compact model of \(\AtDef{i100}\underline EG\).
We use the conventions of \cite{BCH,Kas}.
Lafforgue's assembly map
\[
 \AtDef{i124}\amu_{G,D}\colon\ktop_i(G,D)\longrightarrow K_i(\A(G,D))
\]
is obtained by unconditional descent and pairing with the cut-off
class \cite[\S1.7]{Laf}. We write \(\AtDef{i126}\bmu_{G,D}\) for the
case \(\A(G)=\ell^1(G)\).

Let \(X\) be compact metrizable and suppose that \(G\ltimes X\)
is a-T-menable. We recall why \(\amu_{G,C(X)}\) is an isomorphism
for every unconditional completion. The transformation groupoid
is second countable, locally compact, Hausdorff and \'etale.
Tu's construction \cite[Proposition~3.8]{Tu} gives a proper
affine isometric action on a continuous field of Hilbert spaces.
By Tu's theorem, as stated in \cite[Theorem~3.7 and the
paragraph following Corollary~3.15]{BP}, \(C(X)\) is equivalent
in \(\kk^{G\ltimes X}\) to a separable proper algebra. Forgetting
the \(C(X)\)-structure preserves this equivalence \cite[p.~260]{EM}
and properness. Indeed, for a \(G\ltimes X\)-space with anchor
\(\AtDef{i128}r\colon Z\to X\), the two properness maps agree under
\((g,z)\mapsto((g,r(z)),z)\).

Chabert, Echterhoff and Meyer \cite[\S2]{CEM} proved the reduced
assembly isomorphism for proper coefficients. Lafforgue deduced
the corresponding result for every unconditional completion
\cite[Proposition~1.7.7]{Laf}. By naturality for \(\kk^G\)-classes
\cite[Propositions~1.6.10 and~1.7.4]{Laf} it applies to \(C(X)\)
via the above equivalence.

\section{A convex space of positive definite kernels}\label{sec:space}

If \(G\) is finite take \(\AtDef{i139}X\) to be a point with the trivial action.
The zero function on its finite transformation groupoid is proper
and of negative type. The map \(j\) in \eqref{eq:j} is the identity.
For the construction through Section~\ref{sec:finish} assume that
\(G\) is countably infinite and coarsely embeds into Hilbert space.
Fix a proper integer length as in Section~\ref{sec:inc}, with a
nonidentity element of length one.
We shall use the following consequences of left invariance and
the triangle inequality.
\begin{equation}\label{eq:length}
 d(gt,gr)=d(t,r),\qquad \big||gt|-|t|\big|\leq |g|,\qquad
 \big||t|-|r|\big|\leq d(t,r)
 \qquad(g,t,r\in G).
\end{equation}

\subsection{The kernels and the reference point}
For a real symmetric kernel \(\AtDef{i140}K\colon G\times G\to\R\)
and a finitely supported family \(\AtDef{i141}\lambda=(\lambda_t)_{t\in G}\)
of real numbers put
\[
  \AtDef{i525}Q_K(\lambda)=\sum_{t,r\in G}\lambda_t\lambda_r K(t,r).
\]
Thus \(K\) is positive definite if and only if \(Q_K(\lambda)\geq0\)
for every such \(\lambda\). Let \(\AtDef{i142}\Delta\) be the kernel
which is one on the diagonal and zero elsewhere. We write
\(\AtDef{i143}K\succeq a\Delta\), for \(a\in\R\), if
\[
 Q_K(\lambda)\geq a Q_\Delta(\lambda)
             =a\sum_{t\in G}\lambda_t^2
 \qquad\text{for every finitely supported }\lambda .
\]
This comparison makes sense even when \(K\) does not define a
bounded operator on \(\ell^2(G)\). If \(K\) is positive definite
with diagonal one, then \(|K(t,r)|\leq1\) by considering the
principal matrix on \(\{t,r\}\).

For \(\AtDef{i144}i\in\N\) let
\(\AtDef{i145}\ve_i=2^{-i}\) and \(\alpha_i=\ve_i/8\).
Pass to a subsequence of the kernels in \eqref{eq:coarse}, which
we again denote by \((\AtDef{i146}h_i)_{i\in\N}\), so that
\[
  1-h_i(t,r)\leq\ve_i/8\qquad\text{if }d(t,r)\leq i .
\]
This uses the first limit in \eqref{eq:coarse}. By the second we
can choose strictly increasing integers \(\AtDef{i147}R_i>i\) such that
\[
  h_i(t,r)\leq1/8\qquad\text{if }d(t,r)\geq R_i .
\]
Let \(\AtDef{i148}X_i\) be the space of positive definite kernels \(x_i\) with
\begin{equation}\label{eq:constraints}
 \begin{aligned}
 &\AtDef{i149}x_i(t,t)=1,\qquad 0\leq x_i(t,r)\leq1,\\
 &x_i(t,r)\geq1-\ve_i &&\text{if }d(t,r)\leq i,\\
 &x_i(t,r)\leq1/2 &&\text{if }d(t,r)\geq R_i .
 \end{aligned}
\end{equation}
Put \(\AtDef{i150}X=\prod_{i\in\N}X_i\) with the topology of pointwise
convergence of all entries. Each condition in \eqref{eq:constraints}
and each inequality \(Q_{x_i}(\lambda)\geq0\) is closed and convex.
Thus \(X\) is a closed convex subset of the countable product
\([0,1]^{\N\times G\times G}\). In particular it is compact and
metrizable.

We could take \((h_i)_{i\in\N}\) as a point of \(X\). However, we
shall need to vary its off-diagonal entries independently in both
directions. Decreasing a zero entry would violate nonnegativity,
and even a small change could destroy positive definiteness.
We therefore put
\[
 \AtDef{i151}b_i(t,r)=\alpha_i\Delta(t,r)+\tfrac18+
                        (\tfrac78-\alpha_i)h_i(t,r).
\]
The constant term gives a lower bound for each entry. The diagonal
term gives a lower bound for \(Q_{b_i}\), since
\[
 Q_{b_i}(\lambda)=\alpha_i\sum_{t\in G}\lambda_t^2+
   \tfrac18\Bigl(\sum_{t\in G}\lambda_t\Bigr)^2+
   (\tfrac78-\alpha_i)Q_{h_i}(\lambda).
\]
For \(d(t,r)\leq i\) we have
\(1-b_i(t,r)\leq\alpha_i+(1-h_i(t,r))\leq\ve_i/4\).
For \(d(t,r)\geq R_i\) the diagonal term vanishes and
\(b_i(t,r)\leq1/8+(7/8-\alpha_i)/8\leq1/4\). Thus
\(\AtDef{i155}b=(b_i)_{i\in\N}\) belongs to \(X\) and satisfies
\begin{equation}\label{eq:strict}
 \begin{aligned}
 b_i&\succeq\alpha_i\Delta,\qquad b_i(t,t)=1,\qquad b_i(t,r)\geq1/8,\\
 b_i(t,r)&\geq1-\ve_i/4 &&(d(t,r)\leq i),\\
 b_i(t,r)&\leq1/4 &&(d(t,r)\geq R_i).
 \end{aligned}
\end{equation}

\subsection{A function of negative type on the transformation groupoid}
We now realize the implication from (i) to (iii) of
Skandalis, Tu and Yu \cite[Proposition~6.5]{STY} on our convex
space \(X\). The coordinates of \(X\) allow us to write down the
proper function of negative type directly.
For \(g\in G\) and \(\AtDef{i156}x=(x_i)_i\in X\) put
\[
               \AtDef{i157}(gx)_i(t,r)=x_i(g^{-1}t,g^{-1}r).
\]
This is a continuous affine left action. It preserves positivity by
reindexing the test family and preserves the other constraints by
\eqref{eq:length}. Define
\begin{equation}\label{eq:negativekernel}
 \AtDef{i158}D_x(t,r)=\sum_{i\in\N}(1-x_i(t,r)),\qquad
 \AtDef{i159}\psi(g,x)=D_x(1_G,g^{-1}).
\end{equation}
For fixed \(t,r\) the terms with \(i\geq d(t,r)\) are bounded by
\(\ve_i\). The series converges uniformly in \(x\) on bounded distance
sets. Thus each \(D_x(t,r)\) is continuous as a function of \(x\)
and \(\psi\) is continuous. The sum is nonnegative, symmetric in its
two group arguments and zero on the diagonal. It satisfies
\(D_{gx}(gt,gr)=D_x(t,r)\). In particular
\[
 \psi(g^{-1},gx)=D_{gx}(1_G,g)=D_x(g^{-1},1_G)=\psi(g,x).
\]
For \(g_i,g_j\in G\) we have
\[
 \psi(g_i^{-1}g_j,g_j^{-1}x)
 =D_{g_j^{-1}x}(1_G,g_j^{-1}g_i)=D_x(g_j,g_i).
\]
For \(c_1,\ldots,c_m\) as in \eqref{eq:neg}, the left hand side
of that inequality is therefore
\[
 \AtDef{i160}\lim_{n\to\infty}\sum_{k=1}^n
 \left(\Bigl(\sum_{i=1}^m c_i\Bigr)^2
             -\sum_{i,j=1}^m c_i c_j x_k(g_j,g_i)\right)\leq0
\]
by positive definiteness. Finally, if \(\AtDef{i161}|g|\geq R_m\), the first
\(m\) terms in \(\psi(g,x)\) are each at least \(1/2\), for every
\(x\). Thus \(\psi(g,x)\geq m/2\), proving properness.
This proves a-T-menability of \(G\ltimes X\).

\subsection{Coordinates and the interior estimate}
We want to differentiate polynomial functions on \(X\) with respect
to the entries of the kernels. The diagonal entries are fixed and
\(x_i(t,r)=x_i(r,t)\). We therefore take as our index set
\[
 \AtDef{i172}I=\{(i,\{t,r\})\mid i\in\N,\ t,r\in G,\ t\ne r\}
\]
and write \(\AtDef{i173}x_j=x_i(t,r)\) for \(j=(i,\{t,r\})\).
In particular \(b_j=b_i(t,r)\). To see that partial derivatives
are well defined we shall show that the projection of \(X\) onto
any finite set of these coordinates contains a neighbourhood of
the corresponding projection of \(b\).

We need some control over the size of this neighbourhood. In
Lemma~\ref{lem:poly} we shall estimate the sum of the absolute
values of all the partial derivatives of a polynomial by varying
all its variables at once. The estimate has to be independent of
the number of variables and of how far we translate them by \(G\).
For \(j=(i,\{t,r\})\) put
\[
 \AtDef{i174}gj=(i,\{gt,gr\}),\qquad
 \AtDef{i175}i(j)=\max\{i,d(t,r)\},\qquad \ell(j)=\max\{|t|,|r|\}.
\]
For all the coordinates with \(i(j)\leq m\) we shall obtain a
common radius \(\rho_m>0\). There may be infinitely many such
coordinates. To single out finite sets of them we also bound the
position \(\ell(j)\). By \eqref{eq:length} and finiteness of balls,
\begin{equation}\label{eq:position}
 \begin{gathered}
  (gx)_j=x_{g^{-1}j},\qquad i(gj)=i(j),\qquad
  |\ell(gj)-\ell(j)|\leq |g|,\\
  \AtDef{i7}\#\{j\in I\mid i(j)\leq m,\ \ell(j)\leq R\}<\infty
  \qquad(m\in\N,\ R>0).
 \end{gathered}
\end{equation}

Fix \(i\in\N\). How much can we change the off-diagonal entries
of \(b_i\) without losing positive definiteness? Write the new
kernel as \(b_i+E\), where \(\AtDef{i176}E\colon G\times G\to\R\)
is symmetric with zero diagonal. If the absolute row sums of
\(E\) are bounded by \(\AtDef{i177}\delta\), so are its absolute
column sums. Schur's test with constant weights
\cite[Problem~45]{Halmos} gives
\begin{equation}\label{eq:rows}
 |Q_E(\lambda)|\leq\delta\sum_{t\in G}\lambda_t^2,\qquad
 b_i+E\succeq(\alpha_i-\delta)\Delta
\end{equation}
for every finitely supported real family \(\lambda\), where we
used \eqref{eq:strict} for the second assertion. Restricting the
distance \(d(t,r)\) bounds the number of entries we change in each
row, even if we change infinitely many entries in the kernel.

\begin{lem}\label{lem:interior}
For \(\AtDef{i178}m\in\N\) let \(\rho_m=\alpha_m/(2|B_G(m)|)\).
If \(\AtDef{i179}v\in[-1,1]^I\) and \(v_j=0\) whenever \(i(j)>m\), then
\begin{equation}\label{eq:interior}
                         b+\rho_m v\in X .
\end{equation}
Moreover, \(y=b+\rho_m v\) satisfies \(y_i(t,r)\geq1-\ve_i/2\)
whenever \(d(t,r)\leq i\).
\end{lem}
\begin{proof}
For \(i>m\) we have \(y_i=b_i\). Fix \(i\leq m\) and write
\(y_i=b_i+E\), so that
\[
 E(t,r)=
 \begin{cases}
  \rho_m v_{(i,\{t,r\})},&t\ne r,\\
  0,&t=r.
 \end{cases}
\]
For each \(t\in G\), a nonzero entry \(E(t,r)\) requires
\(r\in tB_G(m)\). Hence
\[
 \sum_{r\in G}|E(t,r)|\leq |B_G(m)|\rho_m
       =\alpha_m/2\leq\alpha_i/2 .
\]
Combining \eqref{eq:rows} with \eqref{eq:strict} gives \(y_i\succeq(\alpha_i/2)\Delta\).
Since \(y_i(t,t)=1\), this also gives \(y_i(t,r)\leq1\).

It remains to check the other entrywise bounds in
\eqref{eq:constraints}. Each entry changes by at most
\(\rho_m\leq\ve_i/16\leq1/32\). Thus \eqref{eq:strict} gives
\(y_i(t,r)\geq1/8-1/32>0\) everywhere and
\(y_i(t,r)\leq1/4+1/32<1/2\) if \(d(t,r)\geq R_i\).
For \(d(t,r)\leq i\) we even have
\(y_i(t,r)\geq1-\ve_i/4-\ve_i/16\geq1-\ve_i/2\).
\end{proof}

Let \(\AtDef{i180}\Pol\) be the algebra of restrictions to \(X\) of
complex polynomials in finitely many of the coordinates \(x_j\).
Suppose two polynomials agree on \(X\). Let \(J\subset I\) be the
finite set of variables occurring in either polynomial and choose
\(m\in\N\) with \(i(j)\leq m\) for all \(j\in J\). By
Lemma~\ref{lem:interior} the two polynomials agree on the box
\[
                    \prod_{j\in J}[b_j-\rho_m,b_j+\rho_m].
\]
They therefore agree as polynomials on \(\R^J\). In particular
their partial derivatives agree, and we can speak of the total
degree of an element of \(\Pol\). We regard the zero polynomial
as satisfying every nonnegative degree bound.

The algebra \(\Pol\) is \(G\)-invariant by \eqref{eq:position}.
It contains the constants, is closed under conjugation and
separates points of \(X\). By the Stone--Weierstrass theorem
\cite[Theorem~4.51]{Folland} it is uniformly dense in \(C(X)\).

\section{Norms on multivectors and the boundary of currents}\label{sec:norms}

We now construct the complex which will replace evaluation at a
fixed point. We need to control three operations on its coefficient
spaces. Contraction by \(dx_j\) occurs in the commutator of the
boundary with multiplication by \(x_j\). Exterior multiplication
occurs in the homotopy formula. Finally the action of \(G\) permutes
the coordinates. Since we shall take a direct sum over all degrees,
the dependence on the degree in each of these estimates matters.

\subsection{Exterior powers}
In Section~\ref{sec:fill} we shall approximate the identity of
\(X\) by affine maps with finite-dimensional image. In the
homotopy between two such maps we shall take exterior products
with the difference of their values at \(x\in X\).
These differences are bounded and become small in each fixed
coordinate. To make them small in norm we give little weight
to the coordinates outside a finite set. At the same time we
need a subexponential bound on the norm of translation by \(g\),
uniform in the exterior degree \(k\). The difficulty is that
\(g\) translates all \(k\) factors.

We borrow from Lafforgue the idea of distributing the effect of a
translation over the factors. On the Rips complex he weights a
simplex exponentially in the \emph{average} distance of its
vertices from the base point \cite[\S2.3.1(d)]{Laf}. Translating
the simplex by \(g\) changes this average by at most \(|g|\),
independently of the number of vertices. In our case \(i(j)\) is
translation invariant and \(\ell(j)\) changes by at most \(|g|\).
Using \(\ell(j)/k^2\) in the weight below bounds the ratio of
the translated weight to the original one by \(1+|g|/k^2\).
The product of \(k\) such ratios is at most \(\exp(2\sqrt{|g|})\),
as we shall see in Lemma~\ref{lem:est}.

Let \(\AtDef{i204}I\) be the set of off-diagonal coordinates of \(X\),
ordered by a fixed enumeration. Write \(\AtDef{i205}\C^{(I)}\) for
the space of finitely supported complex families indexed by \(I\),
\(\AtDef{i207}e_j\) for its \(j\)-th basis vector and
\(\AtDef{i208}dx_j\) for the corresponding coordinate functional.

For \(k\in\N\) and \(\AtDef{i212}J=\{j_1<\cdots<j_k\}\subset I\) put
\[
 \AtDef{i213}e_J=e_{j_1}\wedge\cdots\wedge e_{j_k},\qquad
 \AtDef{i214}dx_J(\AtDef{i211}v_1\wedge\cdots\wedge v_k)
       =\AtDef{i215}\det\bigl(dx_{j_r}(v_s)\bigr)_{r,s=1}^k.
\]
Thus every \(\xi\in\AtDef{i209}\bigwedge^k\C^{(I)}\) has a unique expansion
\[
 \AtDef{i219}\xi=\sum_{\substack{J\subset I\\ |J|=k}}\xi_J e_J,
 \qquad \xi_J=dx_J(\xi),
\]
with only finitely many nonzero coefficients. In degree zero we
use \(\AtDef{i217}e_\varnothing=dx_\varnothing=1\).

\begin{defn}[Weights and exterior norms]\label{def:weights}
Fix \(k\geq1\). For \(j=(i,\{t,r\})\in I\) put
\begin{equation}\label{eq:weights}
 \AtDef{i220}w_{k,j}=\frac{1}{i(j)(1+\ell(j)/k^2)},\qquad
 i(j)=\max\{i,d(t,r)\},\quad \ell(j)=\max\{|t|,|r|\}.
\end{equation}
For \(\xi\in\bigwedge^k\C^{(I)}\) define
\begin{equation}\label{eq:q}
 \AtDef{i226}\|\xi\|_{V_k}=\sqrt{k!}\sup_p
 \left(\sum_{\substack{J\subset I\\ |J|=k}}|\xi_J|^2
                  \prod_{j\in J}p_jw_{k,j}^2\right)^{1/2},
\end{equation}
where \(\AtDef{i227}p=(p_j)_{j\in I}\) ranges over all finitely
supported families of nonnegative real numbers with
\(\sum_{j\in I}p_j=1\).
\end{defn}

Each choice of \(p\) in \eqref{eq:q} gives a seminorm.
Their supremum is finite since \(p_j\leq1\) and only finitely many
coefficients \(\xi_J\) are nonzero.
If \(\xi_J\ne0\), taking \(p\) uniform on \(J\) gives a strictly
positive value. Thus \(\|\cdot\|_{V_k}\) is a norm.

\begin{defn}\label{def:Vk}
Put \(\AtDef{i224}V_0=\C\) and \(\|z\|_{V_0}=|z|\) for \(z\in\C\).
For \(k\geq1\) we call the elements of the algebraic exterior power
\(\bigwedge^k\C^{(I)}\) \emph{finite \(k\)-vectors}. We denote by
\(\AtDef{i225}V_k\) their completion with respect to the norm
\(\|\cdot\|_{V_k}\) of Definition~\ref{def:weights}.
\end{defn}

In degree one, taking point masses in \eqref{eq:q} gives
\(\|v\|_{V_1}=|v|_{w_1}\) for \(v\in\C^{(I)}\), where we write
\[
 \AtDef{i221}|v|_{w_k}=\sup_{j\in I}w_{k,j}|v_j|
 \qquad(v\in\C^I,\ k\in\N),
\]
allowing the value \(+\infty\).

For fixed \(k\) and \(\AtDef{i222}\epsilon>0\), the inequality
\(w_{k,j}\geq\epsilon\) implies \(i(j)\leq1/\epsilon\) and
\(\ell(j)\leq k^2/\epsilon\). By \eqref{eq:position} only finitely
many \(j\) satisfy these bounds. Thus every bounded vector \(v\)
is the limit of its finite truncations in \(|\cdot|_{w_k}\).

We write \(\AtDef{i218}\wedge^kD\) for the operator induced by a linear
map \(D\) on \(\C^{(I)}\). Its zeroth exterior power is the identity
on \(\C\). In \eqref{eq:q} each probability \(p\) gives a Hilbert
space seminorm. We shall vary \(p\) to estimate contraction and
keep it fixed to estimate exterior multiplication.

\begin{lem}\label{lem:est}
For \(j\in I\) and \(k\ge1\) let
\(\AtDef{i230}\iota_j\colon V_k\to V_{k-1}\) denote contraction by \(dx_j\).
On \(e_J\) it deletes \(j\) with sign \(\AtDef{i231}(-1)^{r-1}\) if \(j\)
is the \(r\)-th member of \(J\), and gives zero otherwise.
For \(g\in G\) put \(\AtDef{i232}\sigma_g e_j=e_{gj}\).
For every \(k\in\N_0\), \(\xi\in V_k\) and
\(\AtDef{i527}v\in\ell^\infty(I)\), the following estimates hold
after extension by continuity.
\begin{align}
 \|\iota_j\xi\|_{V_{k-1}}&\le\sqrt{\ev}\,w_{k,j}^{-1}\|\xi\|_{V_k}
 &&(k\ge1),\label{eq:contract}\\
 \|\AtDef{i233}v\wedge\xi\|_{V_{k+1}}&\le \ev^2\sqrt{k+1}\,|v|_{w_{k+1}}\|\xi\|_{V_k}
 &&(k\ge0),\label{eq:wedge}\\
 \|\wedge^k\sigma_g\|_{\B(V_k)}&\le\exp(2\sqrt{|g|})
 &&(k\ge0).\label{eq:growth}
\end{align}
If \(\AtDef{i234}D e_j=d_j e_j\) with \(d_j\in\C\) and \(|d_j|\le u\)
for all \(j\in I\) and some \(u\ge0\), then
\(\|\wedge^kD\|_{\B(V_k)}\le u^k\) for \(k\ge1\).
\end{lem}
\begin{proof}
By density in \(V_k\) and truncation in \(|\cdot|_{w_{k+1}}\) we
may assume that \(\xi\) and \(v\) have finite support. For \(k=1\)
in \eqref{eq:contract} and \(k=0\) in \eqref{eq:wedge} use
\(\|\cdot\|_{V_1}=|\cdot|_{w_1}\).

For \(k\ge2\) replace each probability \(p\) in \eqref{eq:q} by
\(\AtDef{i235}p'=(1-1/k)p+k^{-1}\delta_j\), where \(\delta_j\) is
unit mass at \(j\). Keep only the terms indexed by
\(\AtDef{i236}L\cup\{j\}\), where \(L\subset I\setminus\{j\}\) and
\(|L|=k-1\). Since \(k!p'_j\ge(k-1)!\) and
\(w_{k,\ell}\ge w_{k-1,\ell}\), taking the supremum over \(p\) gives
\[
 \|\xi\|_{V_k}^2\ge w_{k,j}^2(1-1/k)^{k-1}\|\iota_j\xi\|_{V_{k-1}}^2
 \ge \ev^{-1}w_{k,j}^2\|\iota_j\xi\|_{V_{k-1}}^2 .
\]

For \(k\ge1\) fix \(p\) and put
\(\AtDef{i237}D e_j=\sqrt{p_j}w_{k+1,j}e_j\). In the Hilbert norm
for which the \(e_J\) are orthonormal,
\[
 \|(\wedge^{k+1}D)(v\wedge\xi)\|_2
 \le\|Dv\|_2\|(\wedge^kD)\xi\|_2
 \le |v|_{w_{k+1}}(1+1/k)^{2k}\frac{\|\xi\|_{V_k}}{\sqrt{k!}} .
\]
For the first inequality choose an orthonormal basis starting with
\(Dv/\|Dv\|_2\) if \(Dv\ne0\). The second uses \(\sum_{j\in I}p_j=1\)
and \(w_{k+1,j}/w_{k,j}\le(1+1/k)^2\) by \eqref{eq:weights}.
Taking the supremum over \(p\) and multiplying by \(\sqrt{(k+1)!}\)
gives \eqref{eq:wedge} since \((1+1/k)^{2k}\le\ev^2\).

For \(k\ge1\) reindex \(\AtDef{i239}J\mapsto gJ\) in \eqref{eq:q}
and set \(\AtDef{i240}p'_j=p_{gj}\). By \eqref{eq:position},
\[
 \|\wedge^k\sigma_g\|
 \le\left(\sup_{j\in I}\frac{k^2+\ell(j)}{k^2+\ell(gj)}\right)^k
 \le(1+|g|/k^2)^k\le(1+\sqrt{|g|}/k)^{2k}\le\exp(2\sqrt{|g|}).
\]
For diagonal maps use \(\bigl|\prod_{j\in J}d_j\bigr|\le u^k\) in \eqref{eq:q}.
\end{proof}

\subsection{Forms, currents and cycles}
In Euclidean space a \(k\)-current acts on smooth compactly
supported \(k\)-forms, and its boundary is defined by duality
with the exterior derivative \cite[\S\S4.2--4.3]{Morgan}.
On \(X\) we use the continuous \(k\)-forms
\[
  \AtDef{i242}\Omega_k=C(X,V_k^*),\qquad
  \AtDef{i243}\|\omega\|_{\Omega_k}=\sup_{x\in X}\|\omega(x)\|_{V_k^*}
  \qquad(k\in\N_0).
\]
We shall differentiate only polynomial forms. The following lemma
ensures that the values of a boundary on these forms determine it
uniquely.

\begin{lem}\label{lem:polydense}
For each \(k\in\N_0\) the polynomial \(k\)-forms
\[
  \AtDef{i246}\sum_{\substack{J\subset I\\ |J|=k}} f_J\,dx_J,
  \qquad f_J\in\Pol,\quad f_J=0\text{ for all but finitely many }J,
\]
are norm dense in \(\Omega_k\).
\end{lem}
\begin{proof}
For \(k=0\) this is the density of \(\Pol\) in \(C(X)\). Fix \(k\geq1\).
For each finite \(k\)-vector \(\xi\) we have
\[
 \frac{\sqrt{k!}}{k^{k/2}}u(\xi)\le \|\xi\|_{V_k}\le u(\xi),
 \qquad
 \AtDef{i228}u(\xi)=\sup_{\substack{J\subset I\\ |J|=k}}
              |\xi_J|\prod_{j\in J}w_{k,j}.
\]
For the lower bound take \(p\) uniform on \(J\) in \eqref{eq:q}.
For the upper bound keep the terms with distinct indices in
\[
  1=\Bigl(\sum_{j\in I}p_j\Bigr)^k
  \ge k!\sum_{\substack{J\subset I\\ |J|=k}}\prod_{j\in J}p_j .
\]
Thus multiplying the \(J\)-th coefficient by \(\prod_{j\in J}w_{k,j}\)
identifies \(V_k\), up to equivalent norms, with \(\AtDef{i229}c_0\)
on the \(k\)-element subsets of \(I\). Under the dual identification
\(V_k^*\cong\ell^1\), the \(dx_J\) are nonzero multiples of the
coordinate vectors.

The finite coordinate projections converge uniformly on the
compact set \(\omega(X)\subset\ell^1\) for each \(\omega\in\Omega_k\).
This gives uniform approximation by finite sums of the \(dx_J\)
with continuous coefficients. Now use the density of \(\Pol\)
in \(C(X)\).
\end{proof}

\begin{defn}[Exterior derivative]\label{def:exterior}
For \(k\in\N_0\) the \emph{exterior derivative} \(\AtDef{i247}d\)
is the linear map from polynomial \(k\)-forms to polynomial
\((k+1)\)-forms given by
\[
 \AtDef{i248}d(f\,dx_J)=\sum_{j\in I}\partial_j f\,dx_j\wedge dx_J
 \qquad(f\in\Pol,\ J\subset I,\ |J|=k),
\]
where \(\AtDef{i249}\partial_j\) denotes differentiation with respect
to \(x_j\).
\end{defn}

The sum is finite since \(f\) depends on finitely many coordinates.
We have \(d^2=0\) since the partial derivatives commute and the
exterior product is alternating.

Lafforgue uses the graph norm of \(d\) on weighted \(L^p\)-forms
to make the differential bounded \cite[Definition~3.3.1]{Laf}.
Here we put the graph norm on the domain of the boundary on currents.

\begin{defn}[Currents and their boundary]\label{def:currents}
For \(k\in\N_0\) put \(\AtDef{i244}M_k=\Omega_k^*\). We call its
elements \emph{\(k\)-currents} and the dual norm
\(\AtDef{i245}\|\cdot\|_{M_k}\) the \emph{mass norm}.

For \(k\geq1\) let \(\AtDef{i250}N_k\) consist of those \(T\in M_k\)
for which \(\omega\mapsto T(d\omega)\) on polynomial
\((k-1)\)-forms is bounded in the norm of \(\Omega_{k-1}\).
The \emph{boundary} \(\AtDef{i251}\bd T\in M_{k-1}\) is its unique
continuous extension, which exists by Lemma~\ref{lem:polydense}.
Put \(\AtDef{i252}N_0=M_0,\ \bd|_{N_0}=0\) and
\(\AtDef{i253}M_{-1}=\{0\}\). We equip \(N_k\) with the graph norm
\[
 \AtDef{i254}\|T\|_{N_k}=\|T\|_{M_k}+\|\bd T\|_{M_{k-1}} .
\]
\end{defn}

The mass norm thus depends on our choice of \(\|\cdot\|_{V_k}\)
even in finitely many coordinates. Weak-star convergence in \(M_k\)
means pointwise convergence on \(\Omega_k\).

If \(\AtDef{i255}T_n\to T\) and \(\bd T_n\to W\) in the two mass norms then for
each polynomial test form \(\omega\),
\(W(\omega)=\lim_n T_n(d\omega)=T(d\omega)\).
Thus \(T\in N_k\) and \(\bd T=W\). This closed graph proves completeness.
For \(k\ge2\), \((\bd T)(d\omega)=T(d^2\omega)=0\), so \(\bd T\in N_{k-1}\)
and \(\bd^2T=0\). For \(k=1\), \((\bd T)(1_X)=T(d1_X)=0\).

Define \(\AtDef{i256}\epsilon\colon N_0\to\C\) by \(\epsilon(T)=T(1_X)\).
The preceding calculations define the augmented complex
\[
 \cdots\xrightarrow{\bd}N_2\xrightarrow{\bd}N_1
     \xrightarrow{\bd}N_0\xrightarrow{\epsilon}\C\longrightarrow0 .
\]
Each boundary between consecutive \(N_k\)'s is bounded because
\(\|\bd T\|_{N_{k-1}}=\|\bd T\|_{M_{k-1}}\leq\|T\|_{N_k}\).
Point evaluation gives a preimage of \(1\) under \(\epsilon\).
Exactness at the \(N_k\)'s will follow from Proposition~\ref{prop:fill}.

\begin{defn}[Augmented cycles]\label{def:cycles}
We define the spaces of augmented cycles by
\begin{align*}
 \AtDef{i257}Z_0&=\{T\in M_0\mid T(1_X)=0\},\\
 \AtDef{i258}Z_k&=\{T\in M_k\mid T(d\omega)=0
           \text{ for every polynomial }(k-1)\text{-form }\omega\}
                   &&(k\ge1).
\end{align*}
We take the \(\ell^1\)-direct sums
\[
 \AtDef{i259}M=\AtDef{i262}\bigoplus_{k\ge0}^{\ell^1}M_k,\qquad
 \AtDef{i260}N=\bigoplus_{k\ge0}^{\ell^1}N_k,\qquad
 \AtDef{i261}Z=\bigoplus_{k\ge0}^{\ell^1}Z_k .
\]
In each case the norm is the sum of the component norms.
We grade all three spaces by parity of \(k\).
\end{defn}

Each \(Z_k\) is weak-star closed by its defining equations. It has the
inherited mass norm, which equals the graph norm on it.
The formulas above give a bounded map \(\AtDef{i263}\bd\colon N\to Z\) with
\(\AtDef{i264}(\bd T)_k=\bd T_{k+1}\) and norm at most one. In \(N\) the degree-zero
boundary is zero. The scalar augmentation \(T\mapsto T_0(1_X)\) is
recorded separately.

\subsection{Translation and multiplication}\label{sec:actions}
In Section~\ref{sec:finish} we shall define \(\Phi\) by sending
\(fu_g\) to \((fU_g)u_g\) for \(f\in\Pol\) and \(g\in G\).
We now construct the operators \(fU_g\) on \(N\) and prove the
estimate needed to compare spectral radii. The pushforward
\(U_g\) of currents by \(g\) commutes with the boundary.
To see that multiplication by \(f\) preserves the graph domain
we have to estimate the commutator
\(\AtDef{i528}[\bd,f]=\bd f-f\bd\) in the mass norm.

We adapt an idea from Lafforgue's proof for hyperbolic groups.
To lift the class of the trivial representation along
\(\C\to C(Y)\) as in \cite[Theorem~2.2.3]{Laf}, he lets \(C(Y)\)
act by multiplication on the weighted chains of a Rips complex
\cite[\S2.4, p.~57]{Laf}.
Here \(C(Y)\) consists of the bounded functions \(f\) on the
simplices such that \(f(S)-f(S')\) tends to zero as
\(\AtDef{i530}S,S'\) leave finite sets at bounded Hausdorff
distance from one another. To see the point of this condition, consider
a nonempty face \(S'\) of codimension one of an oriented simplex
\(S\). Its coefficient in \([\bd,f]S\) is, up to sign,
\(f(S)-f(S')\). The simplices have uniformly bounded diameter
and number of vertices. Hence the Hausdorff distance from \(S\)
to each such face is uniformly bounded and
\(\|[\bd,f]S\|_{\ell^1}\) tends to zero at infinity. Passing to a
face also changes the average distance of the vertices from the
base point by at most the diameter. Hence \cite[Lemma~2.3.1]{Laf}
gives compactness of \([\bd,f]\).

On currents the differential \(df\) plays the role of these
differences. Even for a coordinate function the commutator fails
to be compact on cycles. We shall show that it extends to a bounded
operator on \(M\) with a predual map. In Lemma~\ref{lem:blocks}
we shall compose this map with a compact operator on forms.

\begin{defn}[Translation and multiplication]\label{def:actions}
We use the \(c_0\)-sum
\[
 \AtDef{i274}\Omega=\{(\omega_k)_{k\ge0}\mid \omega_k\in\Omega_k,\
                    \|\omega_k\|_{\Omega_k}\longrightarrow0\},
 \qquad \AtDef{i275}\|\omega\|_\Omega=\sup_{k\in\N_0}\|\omega_k\|_{\Omega_k}.
\]
For a weak-star continuous operator \(L\) between dual Banach spaces
we write \(\AtDef{i267}L^\flat\) for its predual map, so that
\(L=(L^\flat)^*\) and \(\AtDef{i268}(L_1L_2)^\flat=L_2^\flat L_1^\flat\).

For \(g\in G\) and \(k\in\N_0\) we define the pushforward
\(\AtDef{i265}U_g\colon M_k\to M_k\) as the adjoint of the pullback
\(\AtDef{i266}U_g^\flat\colon\Omega_k\to\Omega_k\) given by
\[
 (U_g^\flat\omega)(x)(\xi)=\omega(gx)((\wedge^k\sigma_g)\xi)
 \qquad(\omega\in\Omega_k,\ x\in X,\ \xi\in V_k).
\]
For \(f\in C(X)\) and \(T\in M_k\) we define
\(\AtDef{i269}fT\in M_k\) by
\((fT)(\omega)=T(f\omega)\) for \(\omega\in\Omega_k\).
\end{defn}

\begin{lem}\label{lem:translation}
We have \(M=\Omega^*\) isometrically via
\(\AtDef{i276}T(\omega)=\sum_{k\in\N_0}T_k(\omega_k)\).
Translation and multiplication are weak-star continuous on \(M\).
For \(g,h\in G\), \(f\in C(X)\) and \(T\in M\) we have
\[
 U_gU_h=U_{gh},\qquad U_g f=(g\cdot f)U_g,\qquad
 \|fT\|_M\leq\|f\|_\infty\|T\|_M.
\]
Each \(U_g\) preserves the augmented complex and commutes with
\(\bd\). Its norm on each of \(M,N,Z\) is at most \(\exp(2\sqrt{|g|})\).
\end{lem}
\begin{proof}
The standard duality between \(c_0\)-sums and \(\ell^1\)-sums
gives \(M=\Omega^*\). On forms, multiplication by \(f\) and
pullback by \(g\) have norms at most \(\|f\|_\infty\) and
\(\exp(2\sqrt{|g|})\), respectively, by \eqref{eq:growth}.
Thus both act on \(\Omega\). The identities follow by duality
from functoriality of pullback and
\(U_g^\flat((g\cdot f)\omega)=fU_g^\flat\omega\).

By \eqref{eq:position} the pullback preserves polynomial forms.
It commutes with \(d\) by the chain rule and fixes \(1_X\).
Hence \(U_g\) preserves \(N\) and the augmentation and commutes
with \(\bd\). The estimate on \(M\) therefore holds also for the
graph norm and on cycles.
\end{proof}

To pass from \(M\) to \(N\) we restrict to \(f\in\Pol\) so that
we can differentiate \(f\omega\) for polynomial forms \(\omega\).
The product rule introduces the term \(df\wedge\omega\).
By \eqref{eq:contract} the norm of contraction by \(dx_j\) is at most
\(\sqrt{\ev}/w_{k,j}\leq\sqrt{\ev}/w_{1,j}\) in every positive
degree. This leads to the following seminorm.

\begin{defn}[Contraction by a differential]\label{def:contraction}
For \(f\in\Pol\) put
\[
 \AtDef{i273}L(f)=\sup_{x\in X}\sum_{j\in I}w_{1,j}^{-1}|\partial_j f(x)|.
\]
For \(k\geq1\) let \(\AtDef{i270}\iota_{df}\colon M_k\to M_{k-1}\)
be the adjoint of exterior multiplication
\(\AtDef{i271}\Omega_{k-1}\to\Omega_k,\ \omega\mapsto df\wedge\omega\),
where for \(x\in X\) and \(\xi\in V_k\)
\[
 (df\wedge\omega)(x)(\xi)
 =\AtDef{i272}\sum_{j\in I}\partial_j f(x)\omega(x)(\iota_j\xi).
\]
Both sums are finite since \(f\) depends on finitely many coordinates.
We put \(\iota_{df}=0\) on \(M_0\).
\end{defn}

\begin{prop}\label{prop:actions}
Let \(f\in\Pol\) and \(g\in G\). The contraction
\(\iota_{df}\colon M\to M\) is weak-star continuous and satisfies
\begin{equation}\label{eq:df}
 \|\iota_{df}\|_{\B(M)}\leq\sqrt{\ev}\,L(f).
\end{equation}
The operator \(fU_g\) preserves \(N\). Its commutator with the
boundary is the map from \(N\) to \(M\) given by
\begin{equation}\label{eq:leibniz}
 [\bd,fU_g]T=\bd(fU_gT)-fU_g\bd T=-\iota_{df}U_gT\qquad(T\in N).
\end{equation}
In particular
\begin{equation}\label{eq:actionbound}
 \|fU_g\|_{\B(N)}
 \leq\bigl(\|f\|_\infty+\sqrt{\ev}\,L(f)\bigr)\exp(2\sqrt{|g|}).
\end{equation}
\end{prop}
\begin{proof}
For \(k\geq1\) and \(\omega\in\Omega_{k-1}\), \eqref{eq:contract}
and \(w_{k,j}\geq w_{1,j}\) give
\[
 \|df\wedge\omega\|_{\Omega_k}
 \leq\sqrt{\ev}\sup_{x\in X}\sum_{j\in I}
    \frac{|\partial_j f(x)|}{w_{k,j}}\|\omega(x)\|_{V_{k-1}^*}
 \leq\sqrt{\ev}\,L(f)\|\omega\|_{\Omega_{k-1}} .
\]
This bound is independent of \(k\). Hence exterior multiplication
acts on the \(c_0\)-sum \(\Omega\) and its adjoint satisfies \eqref{eq:df}.

Let \(T\in N_k\) with \(k\geq1\). For every polynomial
\((k-1)\)-form \(\omega\) the product rule gives
\[
 (fT)(d\omega)=T(d(f\omega))-T(df\wedge\omega)
              =(f\bd T-\iota_{df}T)(\omega).
\]
The right-hand side is bounded in the norm of \(\Omega_{k-1}\).
Thus \(fT\in N_k\) and \(\bd(fT)=f\bd T-\iota_{df}T\).
The identity also holds in degree zero since both sides vanish.
Consequently
\[
 \|fT\|_{N_k}\leq\|f\|_\infty\|T\|_{N_k}
                  +\sqrt{\ev}\,L(f)\|T\|_{M_k}.
\]
Summing over \(k\in\N_0\) and applying Lemma~\ref{lem:translation}
to \(U_g\) proves \eqref{eq:leibniz} and \eqref{eq:actionbound}.
\end{proof}

The following observation explains why we cannot apply Lafforgue's
compactness argument directly.

\begin{lem}\label{lem:noncompact}
For \(j\in I\) the operator \([\bd,x_j]=-\iota_{dx_j}\colon Z_1\to Z_0\)
is not compact.
\end{lem}
\begin{proof}
For \(z\in Z_1\) we have \((\iota_{dx_j}z)(1_X)=z(dx_j)=0\).
Choose \(\AtDef{i529}i\in I\setminus\{j\}\). By Lemma~\ref{lem:interior}
there is \(\AtDef{i531}a>0\) such that \(b+t e_j+r e_i\in X\)
for \(0\leq t,r\leq a\). For \(0<r\leq a\) let \(\AtDef{i532}z_r\)
be integration around the rectangle with vertices
\[
 b,\quad b+a e_j,\quad b+a e_j+r e_i,\quad b+r e_i
\]
in this order. Each oriented side from \(\AtDef{i533}x\) to \(x+v\) contributes
\(\int_0^1\omega(x+tv)(v)\,dt\) on \(\omega\in\Omega_1\).
Thus \(\|z_r\|_{M_1}\leq2a(\|e_j\|_{V_1}+\|e_i\|_{V_1})\), and the
fundamental theorem of calculus gives \(z_r(dh)=0\) for \(h\in\Pol\).
Hence the \(z_r\) form a bounded family in \(Z_1\).

Only the two sides parallel to \(e_j\) contribute to
\[
 (\iota_{dx_j}z_r)(h)
   =\int_0^a\bigl(h(b+t e_j)-h(b+t e_j+r e_i)\bigr)\,dt
   \qquad(h\in C(X)).
\]
For distinct \(r,s\in(0,a]\) the common side cancels and the
remaining two measures have disjoint supports and mass \(a\) each.
Thus \(\|\iota_{dx_j}(z_r-z_s)\|_{M_0}=2a\), which proves the claim.
\end{proof}

How can we still use multiplication by \(f\in\Pol\) on cycles?
For \(z\in Z_k\) with \(k\geq1\) the boundary of \(fz\) is the
cycle \(-\iota_{df}z\). We shall construct a filling operator \(H\)
which is compact for the mass norm and satisfies \(\bd Hy=y\)
for \(y\in Z\) (Proposition~\ref{prop:fill}). Hence
\[
 fz-H\bd(fz)=fz+H\iota_{df}z\in Z_k .
\]
The correction \(H\iota_{df}\colon Z_k\to M_k\) is compact.
In the splitting \eqref{eq:split} the commutator itself occurs
in the lower left block of multiplication by \(f\). This is why
we allow this block to be noncompact in Section~\ref{sec:blocks}.

\section{Smoothing and compact fillings of cycles}\label{sec:fill}

For Banach spaces \(V,W\), let \(\AtDef{i277}\ap(V,W)\) be the operator norm
closure in \(\B(V,W)\) of the finite-rank operators. Its elements are
called approximable. Write \(\AtDef{i278}\ap(V)=\ap(V,V)\). Composition on either
side with a bounded operator preserves approximability, by composing
finite-rank approximants. An operator is compact if the image of the
unit ball has compact norm closure. Approximable operators are compact.
We do not use the converse. In the terminology of Lafforgue
\cite[p.~13]{Laf}, \(T\in\ap(V,W)\) precisely when \((T^*,T)\)
is a compact morphism from the Banach pair \((V^*,V)\) to
\((W^*,W)\). Indeed the rank-one morphisms correspond to rank-one
operators and \(\|T^*\|=\|T\|\).

To split the boundary map \(\bd\colon N\to Z\) in
Section~\ref{sec:blocks}, we want to assign to each \(z\in Z_k\)
a filling \(H_kz\in N_{k+1}\) with \(\bd H_kz=z\), linearly and
with a bound independent of \(k\). For any such choice we have
\[
  \|H_kz\|_{N_{k+1}}=\|H_kz\|_{M_{k+1}}+\|z\|_{M_k}.
\]
Thus \(H_k|_{Z_k}\) is bounded below for the graph norm. We shall
obtain compactness for the mass norm on \(M_{k+1}\).

We construct the fillings by contracting \(X\) to \(b\). Since
\(b\) need not be fixed by \(G\), we have to control how the
fillings change under translation. To this end we follow an idea
of Lafforgue. On the de Rham complex he constructs a
\(G\)-equivariant local parametrix, i.e.\ a homotopy between
the identity and a smoothing operator. He then applies
the geodesic contraction to the smoothed forms. The difference
between the resulting homotopy and each of its translates is a
norm limit of operators with smooth, compactly supported kernels
\cite[Propositions~3.3.2 and~3.3.6(b)]{Laf}.

Here we average straight line homotopies between successive
affine approximations of the identity on \(X\).

\begin{prop}\label{prop:fill}
For each \(k\in\N_0\) there is a weak-star continuous compact
linear operator \(\AtDef{i279}H_k\colon M_k\to M_{k+1}\) with approximable
predual map \(\AtDef{i281}H_k^\flat\colon\Omega_{k+1}\to\Omega_k\)
such that
\begin{equation}\label{eq:fill}
 \|H_k\|\leq\frac{3\ev^2}{\sqrt{k+1}},\qquad
 H_k\AtDef{i280}z\in N_{k+1},\qquad \bd H_kz=z\quad(z\in Z_k).
\end{equation}
Define \(\AtDef{i324}H\colon M\to M\) by \((HT)_0=0\) and
\((HT)_{k+1}=H_kT_k\). Then \(H\) and its predual map
\(\AtDef{i325}H^\flat\colon\Omega\to\Omega\) are approximable.
We have \(H(Z)\subset N\) and \(\bd Hz=z\) for \(z\in Z\).
\end{prop}

To explain why we require a compact predual map, fix \(g\in G\).
The currents \(U_gHz\) and \(HU_gz\) both have boundary \(U_gz\)
for \(z\in Z\). Their difference is therefore a cycle. In
Lemma~\ref{lem:blocks} we shall need to approximate the map
\[
 Z\longrightarrow Z,\qquad z\longmapsto U_gHz-HU_gz
\]
by finite-rank operators \emph{with values in \(Z\)}. Approximating
the two fillings separately in \(M\) may destroy the equality
of their boundaries. We use the fact that the operator
\(U_gH-HU_g\) on \(M\) has compact predual map
\(H^\flat U_g^\flat-U_g^\flat H^\flat\) on \(\Omega\).
Lemma~\ref{lem:cycles} below shows how this gives the desired
approximation on \(Z\).

\subsection{Smoothing in finitely many coordinates}\label{sec:smoothing}
We follow de Rham's method of regularizing currents
\cite[Chapter~III]{deRham}. We would like to translate a current
by a small vector and average the translates against a smooth
density. There are two difficulties. We can do this in only
finitely many coordinates at a time, and even a small translation
may take a point of \(X\) out of \(X\).

For a finite set \(\AtDef{i181}J\subset I\) we regard \(\R^J\)
as the subspace of \(\AtDef{i203}\R^I\) of vectors vanishing
off \(J\), equipped with the sup norm. Our first step is to map
\(X\) into a finite-dimensional affine subspace parallel to
\(\R^J\). We want to be able to move the \emph{whole image}
a little in each of the directions in \(J\) while staying in \(X\).
The idea is to contract towards \(b\). Indeed, for \(x\in X\)
and \(0<\AtDef{i534}\delta<1\) we have
\[
 (1-\delta)x+\delta b+\eta
   =(1-\delta)x+\delta(b+\delta^{-1}\eta).
\]
By Lemma~\ref{lem:interior} the last point in parentheses belongs
to \(X\) for all sufficiently small \(\eta\in\R^J\), independently
of \(x\).

It remains to reduce the number of coordinates. Simply replacing
all entries of \(x\) outside \(J\) by the corresponding entries
of \(b\) could destroy positive definiteness. We shall keep the
first \(n\) kernels of \(x\) on a large ball in \(G\) and use
the kernels of \(b\) outside a larger ball. To interpolate we
use the partition of unity argument of Dadarlat and Guentner
\cite[proof of Theorem~3.2, (3)]{DG}. They trace the gluing argument
to Bell and Dranishnikov \cite{BD} and Bell \cite{Bell}. A related
averaging argument occurs in \cite[proof of Theorem~4.1]{DGExt},
following Anantharaman-Delaroche and Renault \cite{ADR}.

\begin{lem}\label{lem:maps}
There are finite sets \(I_n\) increasing to \(I\), points
\(b^{(n)}\in X\), numbers \(r_n>0\) and diagonal maps
\(D_n\colon\R^I\to\R^I\) with entries in \([0,1]\) and support
\(I_n\) such that for every \(\AtDef{i186}n\geq1\) and
\(\AtDef{i188}\eta\in\R^{I_n}\) with \(\|\eta\|_\infty\leq r_n\)
the affine map
\begin{equation}\label{eq:FN}
 \AtDef{i189}F_n(\cdot,\eta)\colon X\longrightarrow X,\qquad
 F_n(x,\eta)=b^{(n)}+D_n(x-b)+\eta
\end{equation}
is well defined. For every \(j\in I\) we have \((D_n)_{jj}\to1\).
Moreover, for \(1\leq k\leq n\),
\begin{equation}\label{eq:aN}
 \sup_{\substack{x\in X,\ \eta\in\R^{I_n}\\ \|\eta\|_\infty\leq r_n}}
       |F_n(x,\eta)-x|_{w_k}\leq\frac1{n+1}.
\end{equation}
\end{lem}
\begin{proof}
Fix \(n\geq1\) and put
\[
  \AtDef{i190}\delta_n=\frac1{n+1},\qquad
  \AtDef{i191}L_n=\frac{2n}{\delta_n\ve_n},\qquad
  \AtDef{i193}p_t=\begin{cases}
     1 & |t|\leq L_n,\\
     2-|t|/L_n & L_n<|t|<2L_n,\\
     0 & |t|\geq2L_n
  \end{cases}
  \quad(t\in G).
\]
Fix \(x\in X\) and \(1\leq i\leq n\).
Recall that the \emph{Gram kernel} of a family of vectors
\((\AtDef{i526}\zeta_t)_{t\in G}\) in a real Hilbert space is
\((t,r)\mapsto\langle\zeta_t,\zeta_r\rangle\). It is positive
definite since its quadratic form at \(\lambda\) is
\(\|\sum_{t\in G}\lambda_t\zeta_t\|^2\).
By the GNS construction \cite[Theorem~C.1.4]{BHV}, taking the
real part of the inner product, we may write
\[
 x_i(t,r)=\langle\AtDef{i182}\xi_t,\xi_r\rangle,\qquad
 b_i(t,r)=\langle\AtDef{i183}\xi'_t,\xi'_r\rangle
\]
for unit vectors in two real Hilbert spaces. Using the partition
of unity \(\AtDef{i184}(p_t,1-p_t)\), put
\[
 \zeta_t=\AtDef{i185}\sqrt{p_t}\,\xi_t\oplus\sqrt{1-p_t}\,\xi'_t
 \qquad(t\in G).
\]
These vectors have norm one. Their Gram kernel
\begin{equation}\label{eq:gluing}
 \AtDef{i192}z_i(t,r)
    =\sqrt{p_t p_r}\,x_i(t,r)+\sqrt{(1-p_t)(1-p_r)}\,b_i(t,r)
\end{equation}
agrees with \(x_i\) if both arguments lie in \(B_G(L_n)\) and
with \(b_i\) if both have length at least \(2L_n\). If one lies
in the inner ball and the other outside the larger ball, the
two vectors are orthogonal and the entry is zero. In particular,
only the entries indexed by
\[
 \AtDef{i198}I_n=\{j=(i,\{t,r\})\in I\mid i\leq n,\ \ell(j)<2L_n\}
\]
can depend on \(x\). For \(i>n\) put \(z_i=b_i\) and write
\(\AtDef{i195}z(x)=(z_i)_{i\in\N}\).

The interpolation may decrease entries near the diagonal.
To estimate this loss, note that
\[
 1-|p_t-p_r|
 =\min\{p_t,p_r\}+\min\{1-p_t,1-p_r\}
 \leq\sqrt{p_t p_r}+\sqrt{(1-p_t)(1-p_r)}\leq1,
\]
where the last inequality follows from Cauchy--Schwarz.
Thus the entries of \(z_i\) are nonnegative and satisfy the
upper bounds in \eqref{eq:constraints}. For \(d(t,r)\leq i\leq n\)
we have
\[
 |p_t-p_r|\leq\frac{\big||t|-|r|\big|}{L_n}
    \leq\frac{n}{L_n}=\frac{\delta_n\ve_n}{2}
    \leq\frac{\delta_n\ve_i}{2}
\]
by \eqref{eq:length}. Hence
\(z_i(t,r)\geq(1-\ve_i)(1-|p_t-p_r|)\geq1-\ve_i-\delta_n\ve_i/2\).

We now contract towards \(b\). This restores the lower bound
and at the same time allows us to translate in \(\R^{I_n}\).
Put \(\AtDef{i200}r_n=\delta_n\rho_{4L_n}\). For \(j=(i,\{t,r\})\in I_n\)
we have \(d(t,r)\leq|t|+|r|\leq4L_n\), so \(i(j)\leq4L_n\).
For \(\eta\in\R^{I_n}\) with \(\|\eta\|_\infty\leq r_n\),
Lemma~\ref{lem:interior} gives
\(\AtDef{i194}y=b+\delta_n^{-1}\eta\in X\) with
\(y_i(t,r)\geq1-\ve_i/2\) if \(d(t,r)\leq i\). Thus
\[
 F_n(x,\eta)=(1-\delta_n)z(x)+\delta_n y
\]
belongs to \(X\). Indeed, the only condition left to check is
the lower bound for \(d(t,r)\leq i\leq n\), and in this case
\begin{align*}
 (1-\delta_n)z_i(t,r)+\delta_n y_i(t,r)
 &\geq(1-\delta_n)(1-\ve_i-\delta_n\ve_i/2)
          +\delta_n(1-\ve_i/2)\\
 &=1-\ve_i+\delta_n^2\ve_i/2 .
\end{align*}

By \eqref{eq:gluing} this gives \eqref{eq:FN} with
\(\AtDef{i197}b^{(n)}=F_n(b,0)\) and
\[
 \AtDef{i196}(D_n)_{jj}=
 \begin{cases}
 (1-\delta_n)\sqrt{p_t p_r},&j=(i,\{t,r\})\in I_n,\\
 0,&j\notin I_n .
 \end{cases}
\]
The sets \(I_n\) are finite by properness of the length and
increase to \(I\). On each fixed coordinate both cutoff factors
eventually equal one, so \((D_n)_{jj}\to1\).

Finally, fix \(j=(i,\{t,r\})\in I\). If \(i\leq n\) and
\(\ell(j)\leq L_n\), then
\(z(x)_j=x_j\). Hence \(|F_n(x,\eta)_j-x_j|=\delta_n|y_j-x_j|
\leq\delta_n\). On all other coordinates the difference is
bounded by one. If \(i>n\), then \(w_{k,j}\leq1/i\leq\delta_n\).
If \(\ell(j)>L_n\) and \(1\leq k\leq n\), then
\[
 w_{k,j}\leq\frac1{1+L_n/k^2}\leq\frac1{1+n}
\]
since \(L_n=2n(n+1)2^n\geq n^3\). This proves \eqref{eq:aN}.
\end{proof}

Note that the image of \(F_n(\cdot,0)\) lies in
\(b^{(n)}+\R^{I_n}\). The displacement \(b^{(n)}-b\) can have
infinite support when \(G\) is infinite. Indeed, for \(j=(1,\{1_G,r\})\) with
\(|r|\geq2L_n\) we have \(z(b)_j=0\) and hence
\(|b^{(n)}_j-b_j|=(1-\delta_n)b_j\geq(1-\delta_n)/8\).
This explains why we used the weighted norm in \eqref{eq:aN}.

We can now smooth in precisely the directions in which \(F_n\)
depends on \(x\). For \(n\geq1\) fix a nonnegative function
\(\AtDef{i187}\varphi_n\in C_c^\infty(\R^{I_n})\) with
\[
 \AtDef{i12}\supp\varphi_n\subset
   \{\eta\in\R^{I_n}\mid \|\eta\|_\infty<r_n\},\qquad
 \int_{\R^{I_n}}\varphi_n(\eta)\,d\eta=1 ,
\]
where \(\AtDef{i202}d\eta\) denotes Lebesgue measure on \(\R^{I_n}\).
We also include the constant map at \(b\) by setting
\[
 \AtDef{i294}I_0=\varnothing,\quad D_0=0,\quad b^{(0)}=b,\quad
 F_0(x,0)=b.
\]
On \(\R^{I_0}=\{0\}\) we take \(\AtDef{i295}d\eta_0\) to be the
unit point mass at zero and put \(\varphi_0(0)=1\).

For \(n\in\N_0\) let \(\AtDef{i201}\nu_n\) be the probability
measure on \(\R^{I_n}\) given by \(d\nu_n(\eta)=\varphi_n(\eta)\,d\eta\).
We write
\[
 \AtDef{i537}\mathbb E_{\eta\sim\nu_n}[h(\eta)]
   =\int_{\supp\varphi_n}h(\eta)\varphi_n(\eta)\,d\eta
\]
for every \(\nu_n\)-integrable function \(h\) on \(\supp\varphi_n\).
In particular \(\nu_0\) is the unit point mass at zero and
\(\mathbb E_{\eta\sim\nu_0}[h(\eta)]=h(0)\).

\begin{lem}[Smoothing operators]\label{lem:smooth}
For \(n\in\N_0\) let \(\AtDef{i283}S_n\colon M\to M\) be the
adjoint of the following degree-preserving operator on \(\Omega\).
For \(k\in\N_0\), \(\omega\in\Omega_k\), \(x\in X\) and \(\xi\in V_k\) put
\begin{equation}\label{eq:smoothing}
 \AtDef{i284}(S_n^\flat\omega)(x)(\xi)=
   \mathbb E_{\eta\sim\nu_n}
      \bigl[\omega(F_n(x,\eta))((\wedge^kD_n)\xi)\bigr].
\end{equation}
We use the same diagonal entries for \(D_n\) on complex vectors.
Then the following hold.
\begin{enumerate}
\item \(S_n^\flat\) and \(S_n\) are contractions. They vanish in
degrees greater than \(|I_n|\). In degree zero
\(\AtDef{i297}S_0T=T(1_X)\delta_b\), where
\(\delta_x\in M_0\) denotes evaluation at \(x\in X\).
\item \(S_n^\flat\) preserves polynomial forms and commutes with
\(d\) on these forms. We have \(S_n(Z)\subset Z\) and
\(\bd S_nT=S_n\bd T\) for \(T\in N\).
\item For every \(\omega\in\Omega\),
\begin{equation}\label{eq:weak}
   \lim_{n\to\infty}\|S_n^\flat\omega-\omega\|_\Omega=0 .
\end{equation}
\item \(S_n(M)\subset N\) and \(\AtDef{i327}\bd S_n\colon M\to Z\)
is bounded, with a bound which may depend on \(n\).
\item \(S_n^\flat\in\ap(\Omega)\) and \(S_n\in\ap(M)\).
\end{enumerate}
\end{lem}
\begin{proof}
(i) By Lemma~\ref{lem:est} we have \(\|\wedge^kD_n\|\leq1\).
Only the directions \(e_L\) with \(L\subset I_n\), \(|L|=k\),
contribute to \eqref{eq:smoothing}. Their coefficients are
continuous in \(x\) by joint continuity on
\(X\times\supp\varphi_n\). Thus \eqref{eq:smoothing} defines a
contraction on each \(\Omega_k\), zero for \(k>|I_n|\).
For \(n=0\) it sends \(f\in C(X)\) to \(f(b)1_X\), giving
the asserted formula by duality.

(ii) For \(f\in\Pol\) and \(L\subset I\) of cardinality \(k\) we have
\[
 S_n^\flat(\AtDef{i285}f\,dx_L)(x)=
 \bigg(\prod_{j\in L}(D_n)_{jj}\bigg)
 \mathbb E_{\eta\sim\nu_n}\bigl[f(F_n(x,\eta))\bigr]\,dx_L .
\]
This is a polynomial form since \(F_n\) is affine. Pullback by
\(F_n(\cdot,\eta)\) commutes with \(d\) by the chain rule.
Taking the expectation of the finitely many polynomial coefficients
with respect to \(\nu_n\) preserves this identity. Hence for
\(T\in N_k\), \(k\geq1\), and a polynomial \((k-1)\)-form \(\omega\),
\[
 (S_nT)(d\omega)=T(d S_n^\flat\omega)
               =(\bd T)(S_n^\flat\omega)=(S_n\bd T)(\omega).
\]
This proves the assertion, including preservation of \(Z_0\)
since \(S_n^\flat1_X=1_X\).

(iii) In the formula for \(S_n^\flat(f\,dx_L)\) the product tends
to one. By \eqref{eq:aN} with \(k=1\), each of the finitely many
coordinates occurring in \(f\) converges uniformly in \(x\) and
\(\eta\in\supp\varphi_n\) to the corresponding coordinate of \(x\).
Thus \(\mathbb E_{\eta\sim\nu_n}[f(F_n(x,\eta))]\) converges uniformly to \(f(x)\).
Finite sums of polynomial forms are dense in the \(c_0\)-sum
\(\Omega\) by Lemma~\ref{lem:polydense}. For such a sum
\(\AtDef{i287}\omega_0\) and \(\omega\in\Omega\) we have
\[
 \|S_n^\flat\omega-\omega\|_\Omega
 \leq2\|\omega-\omega_0\|_\Omega+\|S_n^\flat\omega_0-\omega_0\|_\Omega .
\]
This gives \eqref{eq:weak}.

(iv) We have to bound the mass of \(\bd S_nT\) in terms of the
mass of \(T\) alone. For this we differentiate the density instead
of the test form. Fix \(k\in\N_0\) and a polynomial \(k\)-form
\(\omega\). Let \(\AtDef{i289}L=\{j_1<\cdots<j_{k+1}\}\subset I_n\).
For \(1\leq r\leq k+1\) differentiation in the \(j_r\)-th output
coordinate of \(F_n(x,\eta)\) amounts to differentiation in the
translation variable \(\AtDef{i290}\eta_{j_r}\).
Writing \(\AtDef{i291}d_L=\prod_{j\in L}(D_n)_{jj}\), we obtain
\begin{align*}
 (S_n^\flat d\omega)(x)(e_L)
 &=d_L\AtDef{i292}\sum_{r=1}^{k+1}(-1)^{r-1}
 \int_{\R^{I_n}}\AtDef{i293}\partial_{\eta_{j_r}}
 \big[\omega(F_n(x,\eta))(e_{L\setminus\{j_r\}})\big]\varphi_n(\eta)\,d\eta\\
 &=d_L\sum_{r=1}^{k+1}(-1)^r
 \int_{\R^{I_n}}\omega(F_n(x,\eta))(e_{L\setminus\{j_r\}})
                \partial_{j_r}\varphi_n(\eta)\,d\eta .
\end{align*}
For integration by parts we use the polynomial expression off \(X\).
The last integral only uses its restriction to \(X\), since the
derivatives of the density are supported in \(\supp\varphi_n\).
Thus each integral in the last sum is bounded by
\[
 \|\omega\|_{\Omega_k}\,\|e_{L\setminus\{j_r\}}\|_{V_k}
             \,\|\partial_{j_r}\varphi_n\|_{L^1(\R^{I_n})}.
\]
Only finitely many \(L\subset I_n\) and degrees occur. Expanding
in the \(dx_L\) therefore bounds \(\|S_n^\flat d\omega\|_{\Omega_{k+1}}\)
by a constant depending only on \(n\) times \(\|\omega\|_{\Omega_k}\).
By duality \(\AtDef{i288}\bd S_n\colon M_{k+1}\to Z_k\) is bounded
in each degree, hence also on the direct sum.

(v) For \(n=0\) both maps have rank one. Fix \(n\geq1\) and
\(0\leq k\leq |I_n|\). By (i) the values of the forms
\(S_n^\flat\omega\) lie in the finite-dimensional span of the
\(dx_L\) with \(L\subset I_n\) and \(|L|=k\). We show that
these forms are equicontinuous for \(\|\omega\|_{\Omega_k}\leq1\).
For \(\AtDef{i313}x,x'\in X\) put \(\Delta=x'-x\). The affine
expressions \(F_n(x',\eta-D_n\Delta)\) and \(F_n(x,\eta)\)
agree for all \(\eta\in\R^{I_n}\). Their common value belongs
to \(X\) wherever either density is nonzero. Thus a change
of variables in \eqref{eq:smoothing} gives
\[
 \|(S_n^\flat\omega)(x')-(S_n^\flat\omega)(x)\|_{V_k^*}
 \leq\int_{\R^{I_n}}|\varphi_n(\eta-D_n\Delta)-\varphi_n(\eta)|\,d\eta .
\]
The right-hand side tends to zero as \(x'\to x\) by continuity
of translations in \(L^1\).

Given \(\AtDef{i319}\epsilon>0\), choose a finite partition of unity
\(\AtDef{i320}(\chi_i)_{i=1}^m\) on \(X\) and points \(x^{(i)}\in X\)
such that for every \(\AtDef{i535}\theta=S_n^\flat\omega\) as above
we have \(\|\theta(x)-\theta(x^{(i)})\|_{V_k^*}<\epsilon\) whenever
\(\chi_i(x)>0\). This is possible by compactness of \(X\). Then
\[
 \left\|\theta-\sum_{i=1}^m\chi_i(\cdot)\theta(x^{(i)})\right\|_{\Omega_k}
 \leq\epsilon .
\]
The sum depends linearly on \(\omega\) and lies in the finite
span of the \(\chi_i dx_L\). This proves approximability in each
degree. Only finitely many degrees occur, so \(S_n^\flat\) and
hence its adjoint \(S_n\) are approximable.
\end{proof}

\subsection{Affine homotopies}
For \(z\in Z_k\) and \(0\leq n<m\) we want to fill \(S_mz-S_nz\).
We join the two affine maps by a straight line and use the homotopy
formula for currents \cite[Chapter~6, (2.32)--(2.33)]{SimonGMT}.

In finite dimensions Iwaniec and Lutoborski \cite{IL} regularize
the Poincar\'e homotopy by averaging its centre, see also
Costabel and McIntosh \cite[(3.9)]{CM}. Here we average both
endpoints independently. This allows us to absorb a change of
the base point \(x\) into the two densities in the proof of
Lemma~\ref{lem:compactK}.

\begin{defn}[Averaged homotopy]\label{def:homotopy}
Fix \(\AtDef{i298}n,m\in\N_0\) with \(n<m\). For
\(\AtDef{i305}\eta_n\in\supp\varphi_n\), \(\eta_m\in\supp\varphi_m\),
\(\AtDef{i299}t\in[0,1]\) and \(x\in X\) put
\[
 \AtDef{i300}R_t(x,\eta_n,\eta_m)
    =(1-t)F_n(x,\eta_n)+tF_m(x,\eta_m).
\]
The linear part in \(x\) is \(\AtDef{i301}D(t)=(1-t)D_n+tD_m\).
The velocity of the segment is
\[
 \AtDef{i538}v(x,\eta_n,\eta_m)
   =\frac{d}{dt}R_t(x,\eta_n,\eta_m)
   =F_m(x,\eta_m)-F_n(x,\eta_n).
\]
We average the two translations with respect to the product
measure \(\AtDef{i286}\nu_n\otimes\nu_m\) on \(\R^{I_n}\times\R^{I_m}\).
For \(k\in\N_0\) define \(\AtDef{i302}K_{n,m,k}\colon M_k\to M_{k+1}\)
as the adjoint of the following map from \(\Omega_{k+1}\) to \(\Omega_k\).
For \(\omega\in\Omega_{k+1}\), \(x\in X\) and \(\xi\in V_k\) put
\begin{equation}\label{eq:hom}
 \begin{aligned}
 &\AtDef{i303}(K_{n,m,k}^\flat\omega)(x)(\xi)\\
 &\quad=\mathbb E_{(\eta_n,\eta_m)\sim\nu_n\otimes\nu_m}
 \biggl[\int_0^1 \omega(R_t(x,\eta_n,\eta_m))
       \bigl(v(x,\eta_n,\eta_m)\wedge(\wedge^kD(t))\xi\bigr)\,dt\biggr].
 \end{aligned}
\end{equation}
Here \(dt\) is Lebesgue measure on \([0,1]\). For \(n=0\) the
first endpoint is \(F_0(x,0)=b\), so we average only over
\(\eta_m\) with respect to \(\nu_m\).
\end{defn}

\begin{lem}\label{lem:homotopy}
For \(0\leq n<m\) and \(k\in\N_0\) the operator in
Definition~\ref{def:homotopy} is well defined and satisfies
\begin{equation}\label{eq:homid}
  K_{n,m,k}z\in N_{k+1},\qquad
  \bd K_{n,m,k}z=S_mz-S_nz\qquad(z\in Z_k).
\end{equation}
With \(\AtDef{i307}\|D(t)\|_\infty=\sup_{j\in I}|D(t)_{jj}|\) we have
\begin{equation}\label{eq:Kbound}
 \|K_{n,m,k}\|\leq\ev^2\sqrt{k+1}
 \sup_{\substack{x\in X,\ \eta_n\in\supp\varphi_n\\ \eta_m\in\supp\varphi_m}}
 |v(x,\eta_n,\eta_m)|_{w_{k+1}}\int_0^1\|D(t)\|_\infty^k\,dt ,
\end{equation}
where the integrand is one for \(k=0\).
\end{lem}
\begin{proof}
By convexity \(R_t(x,\eta_n,\eta_m)\in X\) for all
\((\eta_n,\eta_m)\in\supp\varphi_n\times\supp\varphi_m\).
The range of \(D(t)\) is supported in
\(\AtDef{i304}J=I_n\cup I_m=I_m\), whereas
\begin{equation}\label{eq:moving}
 v(x,\eta_n,\eta_m)=b^{(m)}-b^{(n)}+(D_m-D_n)(x-b)+\eta_m-\eta_n
\end{equation}
may have infinite support. Only the fixed first difference can
have infinitely many nonzero entries. Thus the velocity is bounded
and depends continuously on \(x,\eta_n,\eta_m\) in
\(|\cdot|_{w_{k+1}}\). By Lemma~\ref{lem:est},
\[
 \bigl\|v(x,\eta_n,\eta_m)\wedge(\wedge^kD(t))\xi\bigr\|_{V_{k+1}}
 \leq\ev^2\sqrt{k+1}\,|v(x,\eta_n,\eta_m)|_{w_{k+1}}\|D(t)\|_\infty^k\|\xi\|_{V_k}.
\]
Since \(\nu_n\otimes\nu_m\) has mass one, this gives \eqref{eq:Kbound}.
Only the directions \(\AtDef{i306}e_L\) with \(L\subset J\), \(|L|=k\),
contribute to \eqref{eq:hom}. For each of these the integrand is
continuous on \(X\times\supp\varphi_n\times\supp\varphi_m\times[0,1]\).
Hence \(K_{n,m,k}^\flat\omega\in\Omega_k\). For a polynomial form
the result is again polynomial, since only finitely many coordinates
of \(R_t(x,\eta_n,\eta_m)\) and \(v(x,\eta_n,\eta_m)\) enter the formula.

Let \(\omega\) be a polynomial \(k\)-form and fix \(\eta_n,\eta_m\).
In the finitely many coordinates of \(\omega\), the map
\((t,x)\mapsto R_t(x,\eta_n,\eta_m)\) is polynomial. For \(k\geq1\)
the coefficient of \(dt\) in the pullback of \(\omega\), with
\(dt\) on the left, is the \((k-1)\)-form given by
\[
 \AtDef{i309}\beta_t(x)(\xi)=
 \omega(R_t(x,\eta_n,\eta_m))
   \bigl(v(x,\eta_n,\eta_m)\wedge(\wedge^{k-1}D(t))\xi\bigr)
 \qquad(\xi\in V_{k-1}).
\]
For \(k=0\) this coefficient is zero. Apply the homotopy formula
for forms \cite[Chapter~I, \S4]{BT} and take expectations with
respect to \(\nu_n\otimes\nu_m\). At \(t=1\) the pullback depends
only on \(\eta_m\), so its expectation is \(S_m^\flat\omega\)
by \eqref{eq:smoothing}. At \(t=0\) we similarly obtain \(S_n^\flat\omega\).
Thus
\[
 K_{n,m,k}^\flat d\omega
 =S_m^\flat\omega-S_n^\flat\omega-dK_{n,m,k-1}^\flat\omega ,
\]
where \(\AtDef{i312}K_{n,m,-1}^\flat=0\). Differentiation commutes
with integration since the coefficients are polynomials of bounded
degree in a fixed finite set of variables.
For \(z\in Z_k\) the last term vanishes on evaluation by \(z\), so
\[
 (K_{n,m,k}z)(d\omega)=z(S_m^\flat\omega-S_n^\flat\omega)
                           =((S_m-S_n)z)(\omega).
\]
The right-hand side is bounded in \(\|\omega\|_{\Omega_k}\).
This proves \eqref{eq:homid}.
\end{proof}

We now explain why we average over both endpoints. A change of
\(x\) in \eqref{eq:hom} can be absorbed by translating each of
the two densities. In particular we need no regularity of the form
\(\omega\) beyond continuity.

\begin{lem}\label{lem:compactK}
For \(0\leq n<m\) and \(k\in\N_0\) the operator
\(K_{n,m,k}^\flat\colon\Omega_{k+1}\to\Omega_k\) and its
adjoint \(K_{n,m,k}\) are approximable.
\end{lem}
\begin{proof}
As in the proof of Lemma~\ref{lem:smooth}(v), it suffices to
prove equicontinuity of the image of the unit ball. Indeed,
the values of the image forms lie in the span of the \(dx_L\)
with \(L\subset I_m\) and \(|L|=k\).

Fix \(x,x'\in X\) and put \(\Delta=x'-x\).
For \(\AtDef{i314}i\in\{n,m\}\) make the substitution
\(\AtDef{i315}\eta'_i=\eta_i-D_i\Delta\) in the integral at \(x'\).
By \eqref{eq:FN} we have \(F_i(x',\eta'_i)=F_i(x,\eta_i)\),
so both the segment \(R_t\) and its velocity \(v\) are unchanged.
Only the densities change, to
\(\AtDef{i316}\varphi'_i(\eta_i)=\varphi_i(\eta_i-D_i\Delta)\).
For \(i=0\) the point mass at zero is unchanged.

Wherever either product density is nonzero, both endpoints
belong to \(X\), so \(|v|_{w_{k+1}}\leq1\). By \eqref{eq:wedge}
and \(\|\wedge^kD(t)\|\leq1\), for \(\|\omega\|_{\Omega_{k+1}}\leq1\)
we obtain
\begin{align*}
 &\|(K_{n,m,k}^\flat\omega)(x')-(K_{n,m,k}^\flat\omega)(x)\|_{V_k^*}\\
 &\quad\leq\ev^2\sqrt{k+1}
       \|\varphi'_n\otimes\varphi'_m-\varphi_n\otimes\varphi_m\|_1\\
 &\quad\leq\ev^2\sqrt{k+1}
       \sum_{i\in\{n,m\}}\|\varphi'_i-\varphi_i\|_1.
\end{align*}
The last inequality follows by inserting \(\varphi_n\otimes\varphi'_m\)
and using that each density has integral one. As \(x'\to x\) we
have \(\AtDef{i317}D_i\Delta\to0\) in \(\R^{I_i}\), so continuity of
translations in \(L^1\) gives the desired equicontinuity.
\end{proof}

\subsection{Construction of the filling operator}
As in Lafforgue's construction of the second parametrix on the
Rips complex \cite[\S3.3, pp.~37--39]{LafHyp}, we sum homotopies
between successive chain maps. In Lafforgue's construction the
chain maps eventually collapse any given simplex to the base point.
He fills the successive differences by averaging contractions based
at vertices \cite[Lemma~2.5.6]{Laf},
\cite[Lemma~3.25 and Proposition~3.29]{LafHyp}.
Here we use \eqref{eq:homid} on cycles. This allows us to choose
the sequence of regularizations separately in each degree and to
make the series converge in operator norm.

\begin{proof}[Proof of Proposition~\ref{prop:fill}]
Fix \(k\in\N_0\) and put \(n_0=0\) and \(\AtDef{i321}n_j=2^j(k+1)\) for \(j\geq1\).
Since \(n_j\geq k+1\), Lemma~\ref{lem:maps} gives
\[
 \AtDef{i223}|F_{n_j}(x,\eta)-x|_{w_{k+1}}
       \leq\frac1{n_j+1}\leq\frac{2^{-j}}{k+1}
 \qquad(x\in X,\ \eta\in\supp\varphi_{n_j}).
\]
Define
\begin{equation}\label{eq:H}
 \AtDef{i322}H_k=\sum_{j=0}^\infty K_{n_j,n_{j+1},k}.
\end{equation}
On the first interval \(D(t)=tD_{n_1}\) and
\(|F_{n_1}(x,\eta)-b|_{w_{k+1}}\leq1\) for \(x\in X\) and
\(\eta\in\supp\varphi_{n_1}\). Hence \eqref{eq:Kbound} gives
\[
 \|K_{0,n_1,k}\|\leq\ev^2\sqrt{k+1}\int_0^1t^k\,dt
                 =\frac{\ev^2}{\sqrt{k+1}}.
\]
For the other intervals we have \(\|D(t)\|_\infty\leq1\).
By the triangle inequality the weighted distance between the
endpoints is at most \((2^{-j}+2^{-j-1})/(k+1)\). It follows that
\begin{align*}
 \sum_{j=1}^\infty\|K_{n_j,n_{j+1},k}\|
 &\le\frac{\ev^2}{\sqrt{k+1}}\sum_{j=1}^\infty(2^{-j}+2^{-j-1})
 =\frac{3\ev^2}{2\sqrt{k+1}} .
\end{align*}
This proves the bound in \eqref{eq:fill}. By Lemma~\ref{lem:compactK}
the predual maps of the summands in \eqref{eq:H} are approximable.
Their series has the same norm bounds and hence converges to an
approximable operator \(H_k^\flat\) with adjoint \(H_k\).

Let \(z\in Z_k\) and let \(\omega\) be a polynomial \(k\)-form.
Since \(S_0z=0\), also in degree zero by the augmentation condition,
\eqref{eq:homid} gives, for \(\AtDef{i323}p\geq1\),
\[
 \sum_{j=0}^{p-1}(K_{n_j,n_{j+1},k}z)(d\omega)
 =\sum_{j=0}^{p-1}z\bigl((S_{n_{j+1}}^\flat-S_{n_j}^\flat)\omega\bigr)
 =z(S_{n_p}^\flat\omega).
\]
By convergence in mass on the left and \eqref{eq:weak} on the
right we get \((H_kz)(d\omega)=z(\omega)\). Thus \(H_kz\in N_{k+1}\)
and \(\bd H_kz=z\).

The predual map of the direct sum \(H\) is given by
\((H^\flat\omega)_k=H_k^\flat\omega_{k+1}\).
Both operators are approximable. Indeed, their truncations to
\(\AtDef{i326}k\le m\) are finite sums of approximable maps and
the errors are bounded by
\[
          \sup_{k>m}\|H_k\|\le 3\ev^2/\sqrt{m+2}\longrightarrow0 .
\]
For \(z\in Z\) we have \(\bd H_kz_k=z_k\) in each degree and
\(\|Hz\|_N=\|Hz\|_M+\|z\|_M<\infty\). Thus \(H(Z)\subset N\)
and \(\bd Hz=z\).
\end{proof}

\subsection{Approximation on the space of cycles}
The finite-rank approximations to \(S_n\) in
Lemma~\ref{lem:smooth} need not preserve cycles. We can now
remedy this by first filling a cycle, then smoothing the filling
and taking its boundary.

\begin{lem}\label{lem:cycles}
Let \(\AtDef{i282}W\colon M\to M\) be a bounded weak-star continuous
linear operator with \(W(Z)\subset Z\). If its predual map
\(W^\flat\colon\Omega\to\Omega\) is compact, then
\(\AtDef{i329}W|_Z\in\ap(Z)\). In particular \(S_n|_Z\in\ap(Z)\)
for \(n\geq1\).
\end{lem}
\begin{proof}
By Proposition~\ref{prop:fill} we have \(Hz\in N\) and
\(\bd Hz=z\) for \(z\in Z\). Thus Lemma~\ref{lem:smooth}(ii)
gives
\[
 \AtDef{i328}S_n|_Z=(\bd S_n)H|_Z.
\]
Here \(H|_Z\colon Z\to M\) is approximable and
\(\bd S_n\colon M\to Z\) is bounded by Lemma~\ref{lem:smooth}(iv).
This proves \(S_n|_Z\in\ap(Z)\).

By \eqref{eq:weak} the contractions \(S_n^\flat\) converge to
the identity uniformly on the compact closure of the image of
the unit ball under \(W^\flat\). Hence
\[
 \|W|_Z-(W|_Z)(S_n|_Z)\|
 \leq\|W-WS_n\|=\|(1-S_n^\flat)W^\flat\|\longrightarrow0 .
\]
Each \((W|_Z)(S_n|_Z)\) is approximable on \(Z\), so the same
holds for \(W|_Z\).
\end{proof}

\section{The graph norm and the triangular algebras}\label{sec:blocks}

To show that \(\Theta j_*=\id\) we would like to split off a
copy of the trivial representation from the complex of currents.
The augmentation is equivariant, since
\[
 \epsilon(U_gT)=T(1_X\circ g)=\epsilon(T)
 \qquad(T\in N_0,\ g\in G).
\]
Its section \(\AtDef{i523}\C\to N_0,\ \alpha\mapsto\alpha\delta_b\)
need not be equivariant. Indeed, \(U_g\delta_b=\delta_{gb}\).
Since \(\delta_{gb}-\delta_b\) belongs to \(Z_0\),
Proposition~\ref{prop:fill} gives
\[
  U_g\delta_b-\delta_b=\bd H(\delta_{gb}-\delta_b).
\]
Thus the class of \(\delta_b\) in \(\AtDef{i522}N_0/\bd N_1\) is fixed by \(G\),
even when the line \(\C\delta_b\) is not invariant.

The same distinction occurs in the controlled transfers for the
Farrell--Jones conjecture. For a disc fibre Bartels and Reich
\cite[Remark~5.14]{BR} use the augmentation to compare the
projected transfer with the identity. Bartels, L\"uck and Reich
\cite[Theorem~6.1 and proof of Lemma~6.16]{BLR} explain why
equivariance is needed in only one direction. The augmentation of
small singular chains sends each vertex to \(1\), so it commutes
with the translations occurring in the transferred morphisms.
It thus gives a natural transformation after projection. To
check that its component at each object is a chain homotopy
equivalence, one can tensor the identity of that object with an
ordinary chain homotopy inverse. These inverses need not be
natural. On the full singular complex one can simply include a
point. Bartels and L\"uck use this comparison with the complex
of a point to recover the original \(K_1\)-class after projection
\cite[Propositions~7.2(iii) and~7.3]{BL}.

In our case the action preserves the filtration
\[
  0\subset Z\subset\ker(\bd\colon N\to N)\subset N .
\]
The augmentation identifies the middle quotient with \(\C\)
and the boundary identifies the last quotient with a copy of
\(Z\) shifted up by one degree. We shall split this filtration
by bounded maps. The action then becomes upper triangular, with
the failure of equivariance confined to two entries above the
diagonal. In Section~\ref{sec:finish} we deform these entries
to zero. The two copies of \(Z\) then cancel in opposite parities,
leaving the trivial representation on \(\C\).

\subsection{Splitting the boundary}
Let \(\AtDef{i332}sZ\) be the copy of \(Z\) with degrees increased
by one and use the sum norm on finite direct sums. Recall that
\(S_0T=T_0(1_X)\delta_b\) for \(T\in N\). To find the cycle
component of \(T\) we subtract the chosen filling of \(\bd T\)
and, in degree zero, the current \(S_0T\).
For a path, this amounts to subtracting a chosen connection
with the same endpoints, leaving a closed one-current.

\begin{lem}\label{lem:split}
The map \(\AtDef{i331}Q\colon N\to Z\) given by
\(QT=T-S_0T-H\bd T\) is a bounded projection. The maps
\begin{equation}\label{eq:split}
 \begin{aligned}
 Z\oplus\C\oplus sZ&\longrightarrow N,&
  \AtDef{i333}(z,\alpha,sy)&\longmapsto z+\alpha\delta_b+Hy,\\
 N&\longrightarrow Z\oplus\C\oplus sZ,&
 T&\longmapsto (QT,T_0(1_X),s\bd T)
 \end{aligned}
\end{equation}
are inverse isomorphisms of graded Banach spaces, with \(\C\)
in degree zero. The bounded operator \(\AtDef{i521}HQ\colon N\to N\)
satisfies
\begin{equation}\label{eq:contraction}
 (HQ)^2=0,\qquad \bd HQ+HQ\bd=1-S_0 .
\end{equation}
\end{lem}
\begin{proof}
For \(y\in Z\) we have \(\bd Hy=y\), so by \eqref{eq:fill}
\[
 \|Hy\|_N=\|Hy\|_M+\|y\|_M\leq(3\ev^2+1)\|y\|_Z .
\]
In particular \(H\bd\) is bounded on \(N\). Since \(\bd T\in Z\)
we have \(\bd QT=\bd T-\bd H\bd T=0\). Also
\((QT)_0(1_X)=0\), since \(H\) raises degree. Thus \(Q\) takes
values in \(Z\) and restricts to the identity on \(Z\).
It vanishes on both \(\C\delta_b\) and \(H(Z)\). This proves
that the bounded maps in \eqref{eq:split} are inverse to one
another. Finally \(QH|_Z=0\), \(\bd HQ=Q\) and \(HQ\bd=H\bd\),
which gives \eqref{eq:contraction}.
\end{proof}

This splitting has a counterpart in Lafforgue's resolutions
of the trivial representation by the Rips and de Rham complexes
\cite[Corollary~2.3.4 and Proposition~3.4.1]{Laf}. In the proof of
\cite[Proposition~2.3.3, pp.~60--61]{Laf}, Lafforgue replaces
a contraction \(\AtDef{i539}K\) of the augmented Rips complex by \(K\bd K\)
to obtain a contraction of square zero. This is the normalization
of Skandalis \cite[Lemma~2]{Sk}, reproduced in
\cite[Lemma~1.4.1]{Laf}. Here \(HQ\)
has square zero because it vanishes on the chosen fillings.
On \(\ker S_0\) the complementary projections \(\bd HQ\) and
\(HQ\bd\) have ranges \(Z\) and \(H(Z)\).

The triangular homotopy used below also comes from Skandalis
\cite[Lemma~4]{Sk}. He splits an acyclic complex into boundaries
and their chosen lifts. If the action commutes exactly with the
boundary and modulo compact morphisms with the contraction,
it is upper triangular in this splitting, with compact
off-diagonal block. Scaling that block to zero gives a homotopy
to a degenerate Banach \(\kk\)-cycle. Lafforgue reproduces this
argument in \cite[Proposition~1.4.2]{Laf} and explicitly attributes
it to Skandalis. In Section~\ref{sec:finish} this homotopy
cancels the two copies of \(Z\) in opposite parities, leaving
the scalar summand.

For multiplication by functions the commutator with \(\bd\) need
not even be compact (Lemma~\ref{lem:noncompact}). We therefore
first require commutation modulo approximable operators only
with \(HQ\). In the resulting quotient algebra this leaves an
extra block below the diagonal. Scaling it to zero will let us
impose the second commutation relation on \(K\)-theory
(Lemma~\ref{lem:Kiso}).

In the controlled transfers of Bartels and Reich
\cite[Remark~5.14]{BR} and Bartels, L\"uck and Reich
\cite[proof of Lemma~6.16]{BLR}, the augmentation compares the
projected transfer with the identity by chain homotopy equivalences.
Here the splitting and the two triangular homotopies give the
corresponding cancellation.

\subsection{The operator algebras}
For \(T\in\B(N)\) and \(A,B\in\{Z,\C,sZ\}\) we write
\(\AtDef{i334}T_{A,B}\) for the block of \(T\) from \(B\) to \(A\)
in \eqref{eq:split}. In the entries we identify \(sZ\) with \(Z\)
by \(sy\mapsto y\), forgetting the grading. Thus
\[
 T=\begin{pmatrix}
 T_{Z,Z}&T_{Z,\C}&T_{Z,sZ}\\
 T_{\C,Z}&T_{\C,\C}&T_{\C,sZ}\\
 T_{sZ,Z}&T_{sZ,\C}&T_{sZ,sZ}
 \end{pmatrix},\qquad
 \begin{aligned}
 T_{Z,sZ}z&=QTHz,\\
 T_{sZ,Z}z&=\bd Tz
 \end{aligned}
 \quad(z\in Z).
\]
If \(T\) preserves parity, then \(T_{Z,Z}\) and \(T_{sZ,sZ}\)
are even on \(Z\), whereas \(T_{Z,sZ}\) and \(T_{sZ,Z}\) are odd.

Following \cite[\S1.4]{Laf} we ask for commutation modulo
compact morphisms of Banach pairs, which here amounts to
commutation modulo approximable operators.

\begin{defn}[The triangular algebras]\label{def:triangular}
Among the parity-preserving bounded operators on \(N\) put
\[
 \AtDef{i336}\T=\{T\mid [HQ,T]\in\ap(N)\},\qquad
 \AtDef{i337}\T_0=\{T\in\T\mid [\bd,T]\in\ap(N)\}.
\]
Let \(\AtDef{i335}\J\) be the space of parity-preserving
operators in \(\ap(N)\).
\end{defn}

\begin{prop}\label{prop:triangular}
The spaces \(\T_0\subset\T\) are closed unital subalgebras of
\(\B(N)\) with common closed ideal \(\J\). For a parity-preserving
\(T\in\B(N)\) we have
\begin{align*}
 T\in\T &\iff T_{Z,sZ},\ T_{sZ,sZ}-T_{Z,Z}\in\ap(Z),\\
 T\in\T_0 &\iff T\in\T\ \text{and}\ T_{sZ,Z}\in\ap(Z).
\end{align*}
\end{prop}
\begin{proof}
Write \(\AtDef{i338}\overline A\) for the class of \(A\in\B(Z)\)
modulo \(\ap(Z)\). The map
\begin{equation}\label{eq:outerproduct}
 \AtDef{i339}\rho\colon\B(N)\longrightarrow M_2(\B(Z)/\ap(Z)),
 \qquad T\longmapsto
 \begin{pmatrix}
  \overline{T_{Z,Z}}&\overline{T_{Z,sZ}}\\
  \overline{T_{sZ,Z}}&\overline{T_{sZ,sZ}}
 \end{pmatrix}
\end{equation}
is a continuous homomorphism with kernel \(\ap(N)\). Indeed,
every omitted term in a product factors through \(\C\), and an
operator is approximable if and only if all its blocks are.
By \eqref{eq:split},
\[
 \rho(HQ)=\begin{pmatrix}0&0\\1&0\end{pmatrix},\qquad
 \rho(\bd)=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
A matrix commutes with the first of these if and only if it is
lower triangular with equal diagonal entries. It commutes with
both if and only if it is diagonal with equal diagonal entries.
Taking inverse images under \(\rho\) and restricting to
parity-preserving operators proves the assertions.
\end{proof}

Although \(H\) is compact for the mass norm, we have
\(\|Hz\|_N\geq\|z\|_Z\) for \(z\in Z\). To prove \(fU_g\in\T\),
Proposition~\ref{prop:triangular} allows us to work on \(Z\),
where the mass and graph norms agree.

\begin{lem}\label{lem:blocks}
For \(f\in\Pol\) and \(g\in G\) we have \(fU_g\in\T\).
Moreover, \(U_g\in\T_0\) and in the splitting \eqref{eq:split}
\begin{equation}\label{eq:groupblocks}
 U_g=\begin{pmatrix}
 U_g|_Z & \delta_{gb}-\delta_b & (U_gH-HU_g)|_Z\\
 0&1&0\\
 0&0&U_g|_Z
 \end{pmatrix},
\end{equation}
where the middle column gives the image of \(1\in\C\).
\end{lem}
\begin{proof}
Put \(\AtDef{i340}T=fU_g\) and
\(\AtDef{i341}L=-\iota_{df}U_g\colon M\to M\).
By Lemma~\ref{lem:translation} and Proposition~\ref{prop:actions}
both operators have bounded predual maps on \(\Omega\), and
\eqref{eq:leibniz} gives \(\bd T=T\bd+L\) on \(N\).
For \(\AtDef{i342}z\in Z\) we have \(\bd Tz=Lz\) and
\(\bd THz=Tz+LHz\). Since \(S_0THz=0\) by degree, it follows
from \eqref{eq:split} that
\begin{align*}
 T_{Z,Z}z&=QTz=Tz-S_0Tz-HLz,&
 T_{sZ,Z}z&=Lz,\\
 T_{Z,sZ}z&=QTHz=THz-H(Tz+LHz),&
 T_{sZ,sZ}z&=Tz+LHz .
\end{align*}
Consequently
\begin{align}
 (T_{sZ,sZ}-T_{Z,Z})z&=(LH+S_0T+HL)z,\label{eq:err1}\\
 T_{Z,sZ}z&=(TH-HT-HLH)z.\label{eq:err2}
\end{align}
Both operators in parentheses on the right act on \(M\) and
preserve \(Z\) by the left-hand sides. Their predual maps are
compact, since each summand contains \(H^\flat\) or the rank-one map
\(\AtDef{i343}S_0^\flat\omega=(\omega_0(b)1_X,0,\ldots)\) as a factor.
Lemma~\ref{lem:cycles} gives
\(T_{sZ,sZ}-T_{Z,Z},T_{Z,sZ}\in\ap(Z)\), so \(T\in\T\).

For \(f=1_X\) we have \(L=0\), so \(U_g\in\T_0\).
The four blocks between \(Z\) and \(sZ\) are as above.
The remaining entries follow from \(U_g\delta_b=\delta_{gb}\)
and \(S_0U_g=S_0\).
\end{proof}

In \eqref{eq:groupblocks} the block \((U_g)_{Z,\C}\) records
the choice of \(b\) and has rank at most one. The block
\((U_g)_{Z,sZ}\) measures the failure of the fillings to be
equivariant. For \(z\in Z\) the currents \(U_gHz\) and \(HU_gz\)
have the same boundary \(U_gz\). By \eqref{eq:err2} their
difference defines an approximable operator on \(Z\).
By Proposition~\ref{prop:triangular} and \eqref{eq:groupblocks}
this is equivalent to \(U_g(HQ)U_g^{-1}-HQ\in\ap(N)\).
This is the analogue of Lafforgue's compactness condition on the
translates of the contraction \cite[Proposition~2.3.3]{Laf}.

\section{A relative class in Banach algebra \texorpdfstring{\(K\)}{K}-theory}\label{sec:index}

Under \eqref{eq:split} the two copies of \(Z\) have opposite
parities. We want to compare the even and odd actions by
interchanging these copies. This works modulo approximable
operators on \(\T_0\). To deal with all the operators \(T=fU_g\)
we still have to account for the block
\[
  T_{sZ,Z}=-\iota_{df}U_g|_Z ,
\]
where \(\iota_{df}\) is the contraction from
Definition~\ref{def:contraction}. This block need not be compact
by Lemma~\ref{lem:noncompact}.

The homotopy of Skandalis \cite[Lemma~4]{Sk} used by Lafforgue
in \cite[Proposition~1.4.2]{Laf} deforms an upper triangular
action to its diagonal. We shall use it twice. Here we first
pass to the quotient by \(\J\), where the matrices are lower
triangular, and deform the block \(T_{sZ,Z}\) to zero. On
restricting to constants in Section~\ref{sec:finish} we shall
apply the homotopy directly to the upper triangular action
\eqref{eq:groupblocks}.

\subsection{Homotopy on the quotient}
\begin{lem}\label{lem:Kiso}
For every unconditional completion \(\A(G)\), the inclusion
\(\AtDef{i344}\iota\colon\A(G,\T_0)\to\A(G,\T)\) induces
isomorphisms
\begin{equation}\label{eq:Kiso}
 \iota_*\colon K_i(\A(G,\T_0))
              \xrightarrow{\ \cong\ } K_i(\A(G,\T))
 \qquad(i=0,1).
\end{equation}
\end{lem}
\begin{proof}
By \eqref{eq:quotient}, dividing out the common ideal
\(\AtDef{i345}\A(G,\J)\) gives the inclusion
\[
 \A(G,\T_0/\J)\longrightarrow\A(G,\T/\J).
\]
By \eqref{eq:outerproduct} we can view \(\T/\J\) as an algebra
of lower triangular matrices with equal diagonal entries. For
\(a,b\in\B(Z)/\ap(Z)\) occurring in such a matrix put
\[
 \AtDef{i346}d_t\begin{pmatrix}a&0\\ b&a\end{pmatrix}
       =\begin{pmatrix}a&0\\ tb&a\end{pmatrix},
 \qquad 0\leq t\leq1 .
\]
This is multiplicative by matrix multiplication. It is bounded
for the quotient norm since multiplying \(T_{sZ,Z}\) by \(t\)
and leaving all other blocks fixed defines a bounded linear map
on \(\T\) preserving \(\J\). The induced maps depend continuously
on \(t\) in operator norm and hence so do their coefficientwise
extensions. They fix
\(\A(G,\T_0/\J)\) pointwise and retract \(\A(G,\T/\J)\) onto it
at \(t=0\). Since \(\iota\) is the identity on the common ideal,
the two six-term exact sequences give \eqref{eq:Kiso}.
\end{proof}

\subsection{The even and odd actions}
By Lemma~\ref{lem:Kiso} we may define the index map on
\(K_i(\A(G,\T_0))\) for \(i=0,1\). On the diagonal in
\eqref{eq:groupblocks} each \(Z_k\) occurs in degrees \(k\)
and \(k+1\). To cancel these contributions we shall compare
the even and odd actions of \(\T_0\) on a common Banach space.

Recall from Lemma~\ref{lem:split} that every current in \(N\)
is uniquely of the form \(z+\alpha\delta_b+Hy\) with \(z,y\in Z\)
and \(\alpha\in\C\). The boundary sends this current to \(y\),
whereas \(HQ\) sends it to \(Hz\). Their sum thus interchanges
each cycle and its filling, which have opposite parities. Only
the line \(\C\delta_b\) in degree zero remains unpaired.

\begin{defn}\label{def:parity}
Write \(\AtDef{i348}Z_{\even}=\bigoplus_{k\in 2\N_0}^{\ell^1}Z_k\)
and \(Z_{\odd}=\bigoplus_{k\in 2\N_0+1}^{\ell^1}Z_k\).
Under \eqref{eq:split} the even and odd parts of \(N\) are
\[
 \AtDef{i511}V=N_{\even}=Z_{\even}\oplus\C\oplus sZ_{\odd},
 \qquad N_{\odd}=Z_{\odd}\oplus sZ_{\even}.
\]
Let \(\AtDef{i541}D=\bd+HQ\colon N\to N\). We index the
restrictions of this bounded operator by the parity of their
domains. In the coordinates of \eqref{eq:split} we have
\begin{equation}\label{eq:parity}
 \begin{aligned}
 \AtDef{i512}D_{\even}=D|_V\colon V&\longrightarrow N_{\odd},&
 (z,\alpha,sy)&\longmapsto(y,sz),\\
 \AtDef{i542}D_{\odd}=D|_{N_{\odd}}\colon N_{\odd}&\longrightarrow V,&
 (y,sz)&\longmapsto(z,0,sy)
 \end{aligned}
\end{equation}
for \(z\in Z_{\even}\), \(y\in Z_{\odd}\) and \(\alpha\in\C\).
Write \(\AtDef{i362}e_0=S_0|_V\colon V\to V\) for the projection
onto \(\C\delta_b\).
\end{defn}

For instance, take \(x\in X\). We have
\(\delta_x=(\delta_x-\delta_b)+\delta_b\) with
\(\delta_x-\delta_b\in Z_0\). Thus
\[
 D_{\even}\delta_x=H(\delta_x-\delta_b),\qquad
 D_{\odd}D_{\even}\delta_x=\delta_x-\delta_b .
\]

More generally, applying \(D\) twice recovers both the cycle
and the filling and discards the scalar component. Indeed,
\(\bd^2=(HQ)^2=0\) and \eqref{eq:contraction} give
\[
 D^2=\bd HQ+HQ\bd=1-S_0.
\]
Since \(S_0\) vanishes on \(N_{\odd}\), we obtain
\begin{equation}\label{eq:parity-products}
 D_{\even}D_{\odd}=1_{N_{\odd}},\qquad
 D_{\odd}D_{\even}=1_V-e_0 .
\end{equation}
Thus \(D_{\even}\) is surjective with kernel \(\C\delta_b\),
hence Fredholm of index one.

In the torsion formula recalled by Bartels, Farrell, Jones and
Reich \cite[\S12.1, after (16)]{BFJR}, the sum of the boundary
and a chain contraction \(\AtDef{i540}\gamma\) identifies the
two parities of a contractible mapping cone. The identity
\(\bd\gamma+\gamma\bd=1\) gives \((\bd+\gamma)^2=1+\gamma^2\).
They therefore invert \(\bd+\gamma\) by multiplying it by
\(1-\gamma^2+\gamma^4-\cdots\). This sum is finite since
\(\gamma\) raises degree and the complex is bounded.
For currents there is no upper bound on the degree. Here \(HQ\)
vanishes on the chosen fillings, so the sum reduces to \(1\)
and \(D\) is its own inverse on \(\ker S_0\).

By \eqref{eq:parity-products}, \(D_{\odd}\colon N_{\odd}\to V\)
is an isomorphism onto \(\ker e_0\) with inverse
\(D_{\even}|_{\ker e_0}\).
We transport the odd action to this subspace of \(V\) and
extend it by zero on \(\C\delta_b\). The two actions then agree
modulo approximable operators.

\begin{lem}\label{lem:parity}
For \(T\in\T_0\) write \(\AtDef{i513}T_{\even}=T|_V\) and
\(T_{\odd}=T|_{N_{\odd}}\). With the notation of
Definition~\ref{def:parity}, the maps \(p,q\colon\T_0\to\B(V)\)
given by
\[
 \AtDef{i351}p(T)=T_{\even},\qquad
 \AtDef{i352}q(T)=D_{\odd}T_{\odd}D_{\even}
\]
are bounded algebra homomorphisms. We have \(p(1)-q(1)=e_0\)
and \(p(T)-q(T)\in\ap(V)\) for every \(T\in\T_0\).
\end{lem}
\begin{proof}
Both maps are bounded and \(p\) is multiplicative. For
\(T,T'\in\T_0\), \eqref{eq:parity-products} gives
\[
 q(T)q(T')=D_{\odd}T_{\odd}(D_{\even}D_{\odd})T'_{\odd}D_{\even}
          =q(TT'),\qquad q(1)=1_V-e_0.
\]
By Definition~\ref{def:triangular}, both \([\bd,T]\) and
\([HQ,T]\) are approximable. Restricting their sum to \(V\)
gives \(D_{\even}T_{\even}-T_{\odd}D_{\even}\in\ap(V,N_{\odd})\).
Using \eqref{eq:parity-products} once more, we obtain
\[
 p(T)-q(T)=e_0T_{\even}
       +D_{\odd}(D_{\even}T_{\even}-T_{\odd}D_{\even}).
\]
The first term has rank at most one and the second is approximable.
\end{proof}

The difference \(p(1)-q(1)=e_0\) singles out the following
corner. We use Morita invariance of Banach algebra \(K\)-theory,
observed by Lafforgue and proved by Paravicini \cite{ParMorita}
(see \cite[Theorem~1.2 and the remark following it]{ParKK}).

\begin{lem}\label{lem:corner}
Let \(e_0=S_0|_V\) be the projection onto \(\C\delta_b\) from
Definition~\ref{def:parity}. For every unconditional completion
\(\A(G)\) put \(\AtDef{i353}J_V=\A(G,\ap(V))\).
The corner homomorphism
\[
 \AtDef{i363}\kappa\colon\A(G)\longrightarrow J_V,\qquad
 \sum_{g\in G}a_gu_g\longmapsto\sum_{g\in G}a_ge_0u_g
\]
induces an isomorphism on \(K_i\) for \(i=0,1\).
\end{lem}
\begin{proof}
Put \(\AtDef{i364}W=\ker e_0\). If \(W=0\), then \(\kappa\)
is an isomorphism. Otherwise the decomposition
\(V=W\oplus\C\delta_b\) gives an isomorphism of Banach algebras
\[
 J_V\cong
 \begin{pmatrix}
  \A(G,\ap(W)) & \A(G,W)\\
  \A(G,W^*) & \A(G)
 \end{pmatrix}
\]
under which \(\kappa\) is the lower right inclusion. Indeed,
the block maps extend by \eqref{eq:unorm} and the action on
coefficients is trivial. For
\(\AtDef{i365}w\in W\), \(\xi\in W^*\) and \(g\in G\) the
off-diagonal products are
\[
 (wu_g)(\xi u_{1_G})=\AtDef{i366}(w\otimes\xi)u_g,\qquad
 (\xi u_g)(wu_{1_G})=\xi(w)u_g .
\]
Here \(w\otimes\xi\) sends \(v\in W\) to \(\xi(v)w\).
Since \(W\neq0\), these products span all finitely supported
families with finite-rank and scalar coefficients, respectively.
They are dense in the diagonal corners. Thus \(J_V\) is the
linking algebra of a Morita equivalence, and the result follows
from \cite[Definitions~1.4 and~1.15, Theorem~1.27]{ParKK}.
\end{proof}

We now apply Cuntz's quasihomomorphism construction
\cite{Cuntz,CuntzKK}. We use Paravicini's formulation for
Banach algebras \cite[Definition~2.10 and Proposition~2.11]{ParKK},
which applies since topological \(K\)-theory is split exact
\cite[Proposition~8.3.6]{Blackadar}. By Lemma~\ref{lem:parity}
and \eqref{eq:unorm}, for any unconditional completion
\(\A(G)\) the coefficientwise extensions
\[
 \AtDef{i356}p,q\colon\A(G,\T_0)\rightrightarrows\A(G,\B(V))
\]
are bounded homomorphisms whose difference is bounded with
values in the closed ideal \(J_V\). Thus \((p,q)\) is a
quasihomomorphism from \(\A(G,\T_0)\) to \(J_V\).

\begin{defn}[The index map]\label{def:index}
For \(i=0,1\) let
\(\AtDef{i360}K_i(p,q)\colon K_i(\A(G,\T_0))\to K_i(J_V)\)
be the map induced by the quasihomomorphism \((p,q)\) above,
with \(p\) as the positive component. Using the isomorphism
\(\iota_*\) of Lemma~\ref{lem:Kiso} we define
\begin{equation}\label{eq:index}
 \AtDef{i361}\ind=K_i(p,q)\circ(\iota_*)^{-1}
 \colon K_i(\A(G,\T))\longrightarrow K_i(J_V).
\end{equation}
\end{defn}

\section{Completion and computation of the transfer}\label{sec:finish}

The preceding section gives a map on \(K\)-theory for coefficients
in \(\T\). To apply it to \(C(X)\) we first represent polynomial
coefficients on \(N\). This representation involves derivatives,
so we include its norm in the completion and then show that the
additional norm leaves \(K\)-theory unchanged.

\subsection{The homomorphism on finite sums}
Let \(\AtDef{i376}\Pol\rtimes_{\mathrm{alg}}G\) be the subalgebra of \(\A(G,C(X))\)
of finitely supported sums with coefficients in \(\Pol\) and the product
of Section~\ref{sec:assembly}. It is dense by truncating the group support
and approximating the finitely many remaining entries in \(C(X)\).
Lemma~\ref{lem:blocks} gives a map
\begin{equation}\label{eq:Phi}
 \AtDef{i377}\Phi\colon\Pol\rtimes_{\mathrm{alg}}G\longrightarrow\A(G,\T),\qquad
          \sum_{g\in G} \AtDef{i378}f_g u_g\longmapsto\sum_{g\in G} (f_g U_g)u_g .
\end{equation}
On the right the function stands for multiplication on \(N\).
This is the formula for the left action in Lafforgue's descent
\cite[Proposition~1.5.4]{Laf} on finite sums. Here we retain the
operator coefficients in \(\T\). The estimate \eqref{eq:actionbound}
from Section~\ref{sec:actions} involves both the seminorm
\(L(f_g)\) from Definition~\ref{def:contraction} and the growth
of \(U_g\). In particular it gives no bound on the action of \(\Pol\)
on \(N\) in terms of the uniform norm alone. This is why we
complete the graph of \(\Phi\).
For \(\AtDef{i379}f,h\in\Pol\) and \(g,s\in G\) the product of the images is
\[
  (fU_g)u_g\,(hU_s)u_s
  =(fU_g hU_s)u_{gs}
  =\big(f(g\cdot h)U_{gs}\big)u_{gs}
  =\Phi\big((fu_g)(hu_s)\big).
\]
Here the first equality uses the trivial action on \(\T\), the second
uses covariance from Lemma~\ref{lem:translation}, and the last
uses the action on \(C(X)\). Also
\(\Phi(1_Xu_{1_G})=\AtDef{i380}1_N u_{1_G}\), where \(1_N\) is the identity operator.
Thus \(\Phi\) is a unital homomorphism.

To compare spectral radii we need a bound for \(L(f)\) which is
independent of the number of variables of \(f\). Compare
Wilhelmsen's Markov inequality for the Euclidean gradient on a
convex body \cite[Theorem~3.1]{Wil}. Here Lemma~\ref{lem:interior}
gives a box. Applying the one-variable inequality on two segments
ending at opposite points of this box will give
a bound for the sum of the absolute values of the partial derivatives.

\begin{lem}\label{lem:poly}
Let \(\AtDef{i381}m\in\N\) and \(d,R\in\N_0\), and let
\(\rho_m=\alpha_m/(2|B_G(m)|)\) be the radius from
Lemma~\ref{lem:interior}. If \(f\in\Pol\) has total degree at most
\(d\) and involves only variables \(x_j\) with \(j\in I\),
\(i(j)\leq m\) and \(\ell(j)\leq R\), then
\begin{equation}\label{eq:markov}
              L(f)\le\frac{4m(1+R)d^2}{\rho_m}\|f\|_\infty .
\end{equation}
\end{lem}
\begin{proof}
Suppose first that \(f\) is real. For \(x\in X\) choose
\(\AtDef{i382}v\in[-1,1]^I\) by setting
\(\AtDef{i388}v_j=\operatorname{sgn}(\partial_j f(x))\) for \(j\in I\),
with \(\operatorname{sgn}(0)=0\). Since \(v\) is supported on the
variables of \(f\), the points \(\AtDef{i383}y_\pm=b\pm\rho_m v\)
belong to \(X\) by \eqref{eq:interior}. By convexity the polynomials
\[
 \AtDef{i384}P_\pm(u)=f(x+u(y_\pm-x)),\qquad 0\leq u\leq1,
\]
have sup norm at most \(\|f\|_\infty\). Markov's inequality
\cite[\S5.1]{BE}, rescaled to \([0,1]\), gives
\(|P'_\pm(0)|\leq2d^2\|f\|_\infty\). By the chain rule,
\[
 2\rho_m\sum_{j\in I}|\partial_j f(x)|
    =P'_+(0)-P'_-(0)\leq4d^2\|f\|_\infty .
\]
Applying this to \(\operatorname{Re}f\) and \(\AtDef{i389}\operatorname{Im}f\)
bounds the sum for complex \(f\) by \(4d^2\|f\|_\infty/\rho_m\).
Now use \(w_{1,j}^{-1}=i(j)(1+\ell(j))\leq m(1+R)\) on these
variables and take the supremum over \(x\in X\).
\end{proof}

\subsection{The graph norm and spectral radii}
We take the closures of the graphs of \(\Phi\) from \eqref{eq:Phi}
and of its restriction to constant coefficients. With the maximum
norm on the direct sums, put
\[
\begin{aligned}
 \AtDef{i390}\widetilde\A(G,C(X))
 &=\overline{\{(a,\Phi(a))\mid a\in\Pol\rtimes_{\mathrm{alg}}G\}}
     \subset\A(G,C(X))\oplus\A(G,\T),\\
 \AtDef{i391}\widetilde\A(G)
 &=\overline{\{(a,\Phi(j(a)))\mid a\in\C G\}}
     \subset\A(G)\oplus\A(G,\T_0).
\end{aligned}
\]
Indeed, \(\Phi(j(u_g))=U_gu_g\) and \(U_g\in\T_0\) for all
\(g\in G\) by Lemma~\ref{lem:blocks}. Denote the first coordinate
projections by \(\AtDef{i392}\pi\) and \(\AtDef{i393}\pi_\C\),
respectively, and the second ones by \(\AtDef{i394}\widetilde\Phi\)
and \(\AtDef{i412}\Psi\). With
\(\AtDef{i395}\widetilde j\AtDef{i396}(a,T)=(j(a),\iota(T))\)
we obtain the commutative diagram
\begin{equation}\label{eq:graphsquare}
 \begin{CD}
 \A(G) @<{\pi_\C}<< \widetilde\A(G) @>{\Psi}>> \A(G,\T_0)\\
 @V{j}VV @V{\widetilde j}VV @VV{\iota}V\\
 \A(G,C(X)) @<{\pi}<< \widetilde\A(G,C(X)) @>{\widetilde\Phi}>> \A(G,\T).
 \end{CD}
\end{equation}
Here \(j\) and \(\iota\) are the inclusions from \eqref{eq:j}
and Lemma~\ref{lem:Kiso}, respectively. Both are isometric by
\eqref{eq:unorm}, so \(\widetilde j\) is isometric as well.

We compare spectral radii as in \cite[Lemma~1.7.2]{Laf}.
Lafforgue's lemma gives surjectivity on \(K\)-theory. To obtain
an isomorphism we use Nica's relative version of the density
theorem of Karoubi \cite[p.~109]{Kar} and Swan
\cite[\S\S2.2 and 3.1]{Swan}.

\begin{lem}\label{lem:graph}
For every unconditional completion \(\A(G)\), the first projections
\(\pi\) and \(\pi_\C\) in \eqref{eq:graphsquare} induce
isomorphisms on \(K_i\) for \(i=0,1\).
\end{lem}
\begin{proof}
Both projections are unital and have dense range. By
\cite[Proposition~3.2 and Theorem~1.2]{Nica} it suffices to show
that they preserve spectral radii on matrices over the graphs of
\(\Phi\) and \(\Phi\circ j\) before completion. We adapt Nica's
argument for group rings \cite[Proposition~8.2]{Nica} to
polynomial coefficients.

Let \(\AtDef{i399}l\in\N\), \(a\in M_l(\Pol\rtimes_{\mathrm{alg}}G)\)
and write \(\AtDef{i410}\widetilde a=(a,\Phi(a))\) entrywise.
Choose \(\AtDef{i401}m,R\in\N\) so that each entry of \(a\) is
supported in \(B_G(R)\) and its coefficients have degree at most
\(R\) and use only variables \(x_j\) with \(i(j)\leq m\) and
\(\ell(j)\leq R\). For \(\AtDef{i402}n\in\N\) the same holds for
\(a^n\) with \(R\) replaced by \(nR\). Indeed, support radii and
degrees are subadditive under multiplication. Each variable is
translated by a product of at most \(n-1\) elements of \(B_G(R)\),
so by \eqref{eq:position} its scale \(i(j)\) is unchanged and its
position is at most \(R+(n-1)R=nR\).

Let \(\sum_{g\in G}\AtDef{i518}f_gu_g\) be an entry of \(a^n\).
We apply the derivative estimate to the full coefficient \(f_g\)
after collecting all terms at \(g\in G\).
Then Lemma~\ref{lem:poly} and \eqref{eq:actionbound} give
\[
 \|f_gU_g\|_{\B(N)}\leq C_n\|f_g\|_\infty,\qquad
 \AtDef{i408}C_n=\left(1+\frac{4\sqrt{\ev}\,m(1+nR)(nR)^2}{\rho_m}\right)
              \exp(2\sqrt{nR}).
\]
By unconditionality and \eqref{eq:unorm} the same estimate holds
for each entry of \(\Phi(a^n)\) in terms of the corresponding
entry of \(a^n\). Summing the graph norms gives
\begin{equation}\label{eq:powers}
 \|a^n\|\leq\|\widetilde a^n\|\leq C_n\|a^n\|.
\end{equation}
This also holds for matrices over \(\C G\) since \(j\) and
\(\widetilde j\) are isometric. As \(m\) is fixed, \(\rho_m\)
is independent of \(n\) and \(C_n^{1/n}\to1\). Taking \(n\)-th
roots proves equality of the spectral radii in both cases.
\end{proof}

\subsection{Restriction to constants}
\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
The finite group case was settled in Section~\ref{sec:space}.
Suppose that \(G\) is countably infinite. Fix an unconditional
completion \(\A(G)\) and \(i\in\{0,1\}\). We define
\[
 \AtDef{i411}\Theta=(\kappa_*)^{-1}\circ\ind\circ
          \widetilde\Phi_*\circ(\pi_*)^{-1}
     \colon K_i(\A(G,C(X)))\longrightarrow K_i(\A(G)).
\]
Here \(\pi\) and \(\widetilde\Phi\) are the coordinate projections
in the bottom row of \eqref{eq:graphsquare}. By Lemma~\ref{lem:graph}
each class lifts uniquely along \(\pi_*\) to the \(K\)-theory of
the graph completion \(\widetilde\A(G,C(X))\). Applying
\(\widetilde\Phi_*\) to this lift gives a class in \(K_i(\A(G,\T))\).

Recall from Definition~\ref{def:index} that
\(\ind=K_i(p,q)\circ(\iota_*)^{-1}\). By Lemma~\ref{lem:Kiso}
we can pass to \(K_i(\A(G,\T_0))\) via \((\iota_*)^{-1}\).
The quasihomomorphism \((p,q)\) compares the even and odd
actions of Lemma~\ref{lem:parity} and gives a class in
\(K_i(J_V)\), where \(J_V=\A(G,\ap(V))\). Finally we identify
this group with \(K_i(\A(G))\) by inverting the map induced by
the corner \(\kappa\colon\A(G)\to J_V\) of Lemma~\ref{lem:corner}.
It sends \(u_g\) to \(e_0u_g\), where \(e_0\) is the projection
onto \(\C\delta_b\) from Definition~\ref{def:parity}.

For the inclusion of constants \(j\) from \eqref{eq:j}, the
two squares in \eqref{eq:graphsquare} give
\[
 \Theta j_* (\pi_\C)_*
 =(\kappa_*)^{-1}\ind\,\widetilde\Phi_*\widetilde j_*
 =(\kappa_*)^{-1}K_i(p,q)\Psi_* .
\]
By Lemma~\ref{lem:graph}, \((\pi_\C)_*\) is invertible, so it
suffices to prove \(K_i(p,q)\Psi_*=\kappa_*(\pi_\C)_*\).

After projecting back to the base, the transfer of Bartels and
Reich amounts to tensoring with the singular chains of the fibre
and taking the diagonal action \cite[(5.12) and Lemma~5.13]{BR}.
Here the corresponding action on currents is given by the second
projection \(\Psi\) in the top row of \eqref{eq:graphsquare},
\[
 \Psi(a,\Phi(j(a)))=\sum_{g\in G}a_g U_g u_g
 \qquad(a\in\C G).
\]
By \eqref{eq:groupblocks}, the coefficients of \(\Psi\) lie in
the closed subalgebra of upper triangular operators \(T\in\T_0\)
with \(T_{\C,sZ}=0\).

We now apply the homotopy of Skandalis \cite[Lemma~4]{Sk},
as in \cite[Proposition~1.4.2]{Laf}. For \(\AtDef{i413}0\leq t\leq1\)
multiply \(T_{Z,\C}\) and \(T_{Z,sZ}\) by \(t\), leaving the
diagonal fixed. For \(t>0\) this is conjugation by
\(\operatorname{diag}(t,1,1)\) on the above subalgebra. The
formula extends continuously in operator norm to \(t=0\),
where it gives the diagonal action. Applying it coefficientwise
to \(\Psi\) gives a homotopy \(\AtDef{i417}\Psi_t\) with \(\Psi_1=\Psi\)
and, for \(a\in\C G\),
\[
  \Psi_0(a,\Phi(j(a)))=\sum_{g\in G} a_g
           \AtDef{i418}\operatorname{diag}(U_g|_Z,1,U_g|_Z)\,u_g .
\]
Under \(p\) the displayed diagonal becomes
\(\operatorname{diag}(U_g|_{Z_{\even}},1,U_g|_{Z_{\odd}})\).
Under \(q\) it becomes
\(\operatorname{diag}(U_g|_{Z_{\even}},0,U_g|_{Z_{\odd}})\).
Thus the two copies of \(Z\) cancel in opposite parities.
The remaining block is the action on \(N_0/\bd N_1\) represented
on \(\C\delta_b\). On the dense graph and hence by continuity
we obtain
\[
 p\Psi_0=\AtDef{i419}q\Psi_0+\kappa\pi_\C
 \colon\widetilde\A(G)\longrightarrow\A(G,\B(V)).
\]
The two summands have orthogonal images, since the
coefficients of \(q\Psi_0\) vanish on \(e_0V\) and have range
in \(\ker e_0\). Thus \((p\Psi_0,q\Psi_0)\) is the orthogonal
sum of \((q\Psi_0,q\Psi_0)\) and \((\kappa\pi_\C,0)\).
Using \(\Psi\simeq\Psi_0\) and additivity for orthogonal sums
\cite[Proposition~2.11(2), (5) and~(6)]{ParKK} we get
\begin{align*}
 K_i(p,q)\Psi_*&=K_i(p\Psi_0,q\Psi_0)\\
 &=K_i(q\Psi_0,q\Psi_0)+K_i(\kappa\pi_\C,0)
   =\kappa_*(\pi_\C)_* .
\end{align*}
This proves \(\Theta j_*=\id\).
\end{proof}

\section{Rapid decay and the reduced comparison}\label{sec:compare}

For groups with rapid decay the implication from unconditional
assembly to reduced assembly is due to Lafforgue
\cite[Corollary~0.0.4]{Laf}. We use his comparison with the
reduced group algebra in the more general form recently obtained
by Ma, Tiwari and Yu \cite[Theorem~1.6]{MTY}.

For \(f=\sum_{g\in G} f_g u_g\in\C G\) write
\(\AtDef{i430}\lambda(f)=\sum_{g\in G} f_g\lambda_g\) for the corresponding
convolution operator on \(\AtDef{i20}\ell^2(G)\) and put
\(\AtDef{i431}\|f\|_2=(\sum_{g\in G}|f_g|^2)^{1/2}\).

\begin{defn}[Jolissaint {\cite{Jol}}]\label{def:rd}
Let \(|\cdot|\) be a length on \(G\). We say that \(G\) has
\emph{rapid decay} with respect to this length if there are
\(\AtDef{i432}C\geq1\) and \(s\geq0\) such that
\begin{equation}\label{eq:rd}
 \|\lambda(f)\|\leq C(1+R)^s\|f\|_2
 \qquad(R\geq0,\ f\in\C G,\ \supp f\subset B_G(R)).
\end{equation}
\end{defn}
For finitely generated groups we use a word length associated to a
finite generating set. The choice of this set does not matter since
any two word lengths are bi-Lipschitz equivalent.
For the original estimate on free groups see \cite{Haag} and
for the equivalent formulations of rapid decay see \cite{Cha}.

For a nonempty finite set \(\AtDef{i500}F\subset G\), let
\[
 \AtDef{i517}c(F)=\sup\{\|\lambda(f)\|\mid f\in\C G,\ \supp f\subset F,\
                                \|f\|_2=1\}
\]
be its Haagerup content \cite{BedCon}. For \(H\leq G\) this
quantity is the same in \(H\) and \(G\) whenever \(F\subset H\).
Indeed, \(\lambda_G|_H\) is a direct sum of copies of \(\lambda_H\),
one for each right coset of \(H\). We write \(F^n\) for the set
of products of \(n\) elements of \(F\).

\begin{cor}\label{cor:allsub}
Let \(G\) be a countable discrete group coarsely embeddable into
Hilbert space. Suppose that
\begin{equation}\label{eq:finitepowers}
 \liminf_{n\to\infty} c(F^n)^{1/n}=1
 \qquad\text{for every nonempty finite }F\subset G .
\end{equation}
Then reduced assembly with trivial coefficients and the comparison
from \(\ell^1\) to the reduced group \(C^*\)-algebra are
isomorphisms on \(K\)-theory for \(G\) and all its subgroups.
\end{cor}
\begin{proof}
Both hypotheses pass to subgroups, so it suffices to treat \(G\).
Consider Lafforgue's maximal unconditional completion \(\A(G)\)
for the reduced norm \cite[before Corollary~0.0.3]{Laf}, given by
\begin{equation}\label{eq:regularnorm}
 \AtDef{i433}\|f\|_{\A}=\|\lambda(|f|)\|,\qquad
 |f|=\sum_{g\in G}|f_g|u_g .
\end{equation}
For each finitely generated subgroup \(H\leq G\), take a finite
symmetric generating set \(F\) of \(H\) containing \(1_G\). Then \(F^n=B_H(n)\), so
\eqref{eq:finitepowers} says that \(H\) has zero lower decay rate
in the sense of \cite[\S1, after (1.7)]{MTY}. By \cite[Theorem~1.6]{MTY}
the inclusion \(\A(H)\to C_r^*(H)\) induces an isomorphism on
\(K\)-theory. Both norms restrict isometrically to \(\C H\) by
the coset decomposition above. Taking the directed union over
\(H\) and using continuity \cite[\S\S5.2.4 and 8.1.5]{Blackadar}
gives the same conclusion for \(G\).

Since \(|f^*|=|f|^*\) and
\(|\lambda(f)\xi|\leq\lambda(|f|)|\xi|\) for \(\xi\in\ell^2(G)\),
the norm in \eqref{eq:regularnorm} is invariant under the
involution and dominates the reduced norm. Thus reduced assembly
is the composite of \(\amu_{G,\C}\) with this isomorphism
\cite[Proposition~1.7.6]{Laf}. Theorem~\ref{thm:main} and the
first diagram in the introduction give both assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:rd}]
Given a nonempty finite \(F\subset G\), choose \(R\) with
\(F\subset B_G(R)\). Then \(F^n\subset B_G(nR)\), so \eqref{eq:rd}
gives \(1\leq c(F^n)\leq C(1+nR)^s\). Now apply
Corollary~\ref{cor:allsub}.
\end{proof}

Subexponential decay on each finitely generated subgroup
\cite[Definition~2.4 and Remark~2.5]{KPT} suffices as well.
Indeed, for \(F\) as in \eqref{eq:finitepowers}, a word ball of
radius \(nR\) in \(\langle F\rangle\) contains \(F^n\) for some
\(R\) independent of \(n\). Thus \(c(F^n)^{1/n}\) even converges
to one. In this case the comparison also follows from Nica's
spectral radius criterion \cite[Proposition~8.2 and Theorem~1.2]{Nica}
applied to
\[
 \|\lambda(f)\|\leq\|f\|_\A\leq c(F)\|f\|_2
                    \leq c(F)\|\lambda(f)\|
 \qquad(f\in\C G,\ \supp f\subset F).
\]
The last inequality follows by evaluating at \(\delta_{1_G}\).

\section{Mapping class groups and further applications}\label{sec:examples}

\subsection{Mapping class groups}
\begin{proof}[Proof of Corollary~\ref{cor:mcg}]
The group \(\Mod(\Sigma_{g,n})\) is finitely generated \cite{FM},
exact by Hamenst\"adt \cite[Theorem~1]{Ham} and Kida
\cite[Appendix~C]{Kida}, and has rapid decay by Behrstock and
Minsky \cite[Theorem~1.1]{BM}. For the corrected proof via the
centroid property see Sapir \cite[Theorems~2.3 and~3.1]{Sap}.
Thus Corollary~\ref{cor:rd} applies.
\end{proof}

In particular the following finitely generated subgroups are exact
and have rapid decay for their own word lengths. Indeed exactness
passes to subgroups \cite[Chapter~2]{BO} and the word length of a
finitely generated subgroup dominates the restricted length up to
a constant \cite[Remark~4.3(1)--(2)]{Cha}.

Write \(\Sigma_g=\Sigma_{g,0}\).

\begin{enumerate}
\item \emph{Level subgroups.} For \(m\geq3\), let
\[
 \Mod(\Sigma_g)[m]=
 \ker\bigl(\Mod(\Sigma_g)\to
       \operatorname{Aut}(H_1(\Sigma_g;\mathbb Z/m\mathbb Z))\bigr).
\]
This kernel has finite index and is torsion-free by Serre's
theorem \cite[Chapter~6]{FM}. Thus for \(g\geq3\) and
\(H=\Mod(\Sigma_g)[m]\), Corollary~\ref{cor:mcg} gives
\[
 K_i(BH)\ \cong\ K_i(C_r^*(H)),
\]
using the identification \(K_i^H(\underline EH)=K_i(BH)\) for
torsion-free groups \cite{BCH}. Here \(K_i(BH)\) is the direct
limit of \(K\)-homology over compact subspaces of \(BH\).

\item \emph{Torelli groups.} For \(g\geq3\) the group
\[
 \mathcal I_g=\ker\bigl(\Mod(\Sigma_g)\to
             \operatorname{Aut}(H_1(\Sigma_g;\mathbb Z))\bigr)
\]
is finitely generated by Johnson's theorem \cite{Johnson,CEP}.

\item \emph{Johnson kernels.} The subgroup \(\mathcal K_g\) generated
by the Dehn twists about separating simple closed curves in \(\Sigma_g\)
is finitely generated for \(g\geq4\). In fact every subgroup between
\([\mathcal I_g,\mathcal I_g]\) and \(\mathcal I_g\) is finitely generated
in this range \cite[Theorem~A]{CEP}.

\item \emph{Handlebody groups.} Let \(V_g\) be an oriented three-ball
with \(g\) one-handles attached and identify its boundary with
\(\Sigma_g\). The handlebody group consists of the mapping classes of
\(\Sigma_g\) extending over \(V_g\). It is a finitely presented subgroup
of \(\Mod(\Sigma_g)\) \cite[\S1]{HH}, so the conclusion applies for
\(g\geq3\), despite the exponential distortion proved in \cite{HH}.
\end{enumerate}

\subsection{Hierarchical hyperbolicity}
We use the definition of a hierarchically hyperbolic group in
\cite[Definition~1.21]{BHS}. In particular the hierarchical
structure pulls back to the group with its word metric.

\begin{cor}\label{cor:hhg}
Every hierarchically hyperbolic group and all its subgroups satisfy
the reduced Baum--Connes conjecture with trivial coefficients.
\end{cor}
\begin{proof}
By \cite[Theorem~7.3 and Corollary~7.9]{BHS} the group admits
a finite-rank coarse median and has rapid decay. Its Cayley graph
for a finite generating set is geodesic and has bounded valence,
hence at most exponential growth. By \cite[Theorem~6.5]{SW} it
has property A. Hence it coarsely embeds into Hilbert space
by Section~\ref{sec:inc} and Corollary~\ref{cor:rd} applies.
\end{proof}

We recall how to ensure equivariance in the rapid decay argument,
in view of Zeidler's observation in \cite[Remark~3.6, footnote~5]{Sap}.
The coarse median \(m\colon G^3\to G\) of \cite[Theorem~7.3]{BHS}
is equivariant up to a uniform error \(D\)
\cite[\S7, before Theorem~7.1]{Mang}. Thus for \(x,y\in G\)
and \(I_r(x,y)=\{z\in G\mid d(z,m(x,y,z))\leq r\}\) we have
\[
 I_r(x,y)\subset C(x,y):=\bigcup_{t\in G}t I_r(t^{-1}x,t^{-1}y)
                  \subset I_{r+D}(x,y).
\]
The sets \(C(x,y)\) are equivariant. Since \(d(x,m(x,y,x))\)
is uniformly bounded, \(x\in I_r(x,y)\subset C(x,y)\) for all
sufficiently large \(r\). Increasing \(r\) if necessary, the
first inclusion also gives a common point for each triangle. The
second gives the linear diameter bound and the polynomial bound
on \(\#(C(x,y)\cap B(x,R))\) in \(R\)
\cite[Lemmas~9.2--9.3 and Proposition~9.8]{Bow}. This gives the
Chatterji--Ruane criterion \cite[Proposition~1.7]{CR} in the form
of \cite[Definition~3.2 and Theorems~3.4 and~2.3]{Sap}.

We give three applications of Corollary~\ref{cor:hhg}.

\begin{enumerate}
\item \emph{Artin groups of large and hyperbolic type.}
Let \(S\) be a finite set and assign to each unordered pair \(a,b\)
of distinct elements a label \(m_{ab}\in\{3,4,\ldots\}\cup\{\infty\}\).
The Artin group has generating set \(S\). For each finite label the two
alternating words of length \(m_{ab}\) in \(a,b\), starting with \(a\)
and \(b\) respectively, are required to agree. Infinite labels impose
no relation. These label restrictions define large type. Hyperbolic
type means that the Coxeter group obtained by also imposing \(a^2=1\)
for \(a\in S\) is word hyperbolic.
Hagen, Martin and Sisto \cite[Theorem~A]{HMS} prove
hierarchical hyperbolicity in this case. Earlier results include the
subclasses in \cite[Corollary~1.2]{CHR} and all groups with every
finite label at least five \cite[Corollary~1.7]{Hae}.

\item \emph{Quotients by powers of Dehn twists.}
Fix \(g\geq3,\ n\geq0\) and put \(G=\Mod(\Sigma_{g,n})\). For a positive
integer \(k\) let \(N(k)\) be the normal subgroup generated by
\(T_\gamma^k\) as \(\gamma\) ranges over essential nonperipheral simple
closed curves and \(T_\gamma\) denotes the Dehn twist about \(\gamma\).
These curves are neither null-homotopic nor homotopic to a puncture.
By \cite[Theorem~2]{BHMS} there is an integer \(k_0\geq1\), depending
on the surface, such that \(G/N(k)\) is hierarchically hyperbolic for
every positive multiple \(k\) of \(k_0\). Corollary~\ref{cor:hhg} applies
to each such quotient. The analogous closed genus-two quotients for
sufficiently divisible powers already appear in the stronger result
of Nishikawa and Petrosyan \cite[Corollary~6.10]{NP}.

\item \emph{Bounded central extensions.}
Consider an exact sequence \(1\to Z\to E\to G\to1\) with \(Z\)
a finitely generated abelian group contained in the centre of \(E\).
It is bounded if a section \(\sigma\colon G\to E\) of the quotient map
can be chosen with \(\sigma(1_G)=1_E\) and
\[
 (x,y)\longmapsto\sigma(x)\sigma(y)\sigma(xy)^{-1}\in Z
\]
having finite image. For finitely generated \(Z\) this is equivalent
to boundedness in a word metric. If \(G\) is hierarchically hyperbolic,
so is \(E\), by Fournier-Facio, Mangioni and Sisto
\cite[Theorem~1.3]{FMS}.

For instance, take \(G=\Mod(\Sigma_g)\) with \(g\geq4\).
The central extension by \(\mathbb Z\) defined by the Maslov cocycle
in \cite[\S\S2--3]{GM} is bounded. Indeed its cocycle values are
signatures of symmetric forms on subspaces of a Lagrangian in
\(H_1(\Sigma_g;\R)\), a maximal isotropic subspace for the intersection
form. Such a Lagrangian has dimension \(g\), so the absolute signature
is at most \(g\). The base is hierarchically hyperbolic
\cite{BHS,FMS}. By \cite[Proposition~10.1]{GM}, the universal central
extension of \(G\) is an index-four subgroup of this Maslov extension.
Hence Corollary~\ref{cor:hhg} also applies to the universal central
extension.
\end{enumerate}

\subsection{Graph products}
Let \(\Gamma\) be a finite simplicial graph with vertex set \(V\)
and edge set \(E\). For \(v\in V\) let \(G_v\) be a finitely generated
exact group with rapid decay. The graph product is the quotient of
the free product of the \(G_v\) obtained by imposing
\([G_v,G_w]=1\) for each \(\{v,w\}\in E\). It is finitely
generated and exact by Caspers and Fima
\cite[Remark~3.13 and Corollary~3.17]{CF}. Rapid decay follows
from Ciobanu, Holt and Rees \cite{CHRGraph}. Thus
Corollary~\ref{cor:rd} applies to the graph product and all its subgroups.
For instance one may use higher-genus mapping class groups or their
finitely generated subgroups at every vertex. Complete graphs and
graphs without edges give respectively finite direct products and
free products.

\subsection{Relatively hyperbolic groups}
Let \(G\) be finitely generated and hyperbolic relative to finitely many
finitely generated exact subgroups \(H_1,\ldots,H_m\) with rapid decay.
We use relative hyperbolicity in Bowditch's sense. Ozawa
\cite[Corollary~3]{OzaRel} gives exactness. Rapid decay follows
from Dru\c{t}u and Sapir \cite{DS}, with
the corrected argument in \cite[Theorems~2.8 and 3.15]{Sap}.
Corollary~\ref{cor:rd} therefore applies, for example when all the
peripheral subgroups are finitely generated subgroups of finite-type
mapping class groups. The result uses no assumption of residual
finiteness on the peripheral subgroups. For a different hypothesis
which gives an assembly theorem with coefficients, see
\cite[Theorem~6.2]{NP}.

\subsection{Scope and earlier results}
Several of these classes overlap with earlier results. For
word-hyperbolic groups and for groups with the Haagerup property,
Baum--Connes with coefficients is known by Lafforgue \cite{LafHyp}
and Higson and Kasparov \cite{HK}, respectively. For lattices in
simple real rank-one Lie groups with finite centre and cocompact
lattices in \(\mathrm{SL}_3(\R)\) and \(\mathrm{SL}_3(\C)\) see
\cite{CR,Laf,NP}. More generally Ma, Tiwari and Yu
\cite[Theorem~1.1]{MTY} prove the conjecture with trivial
coefficients for cocompact
lattices in Lie groups with finitely many components and reductive
identity component.

For \(\mathrm{SL}_3(\mathbb Z)\) unconditional assembly, even with
coefficients, already follows from \cite[Theorem~0.0.2]{Laf}.
Rapid decay fails \cite[p.~9]{Laf}, \cite[\S1]{Cha}, so
Corollary~\ref{cor:rd} makes no assertion about its reduced
assembly map.

For an example outside both the exact and the a-T-menable groups,
take a nonexact group \(\AtDef{i83}L\) with the Haagerup property as
in \cite[Theorem~2]{Os} and put
\(\AtDef{i84}G=L\times\mathrm{SL}_3(\mathbb Z)\).
The first factor coarsely embeds by a proper affine isometric
action, the second by exactness \cite[Theorem~6]{GHW}. Hence their
product coarsely embeds by Section~\ref{sec:inc}.
Thus Theorem~\ref{thm:main} applies. The subgroup \(L\) rules out
exactness. The infinite property~\(\mathrm{(T)}\) subgroup
\(\mathrm{SL}_3(\mathbb Z)\) rules out the Haagerup property
\cite[Example~1.7.4(i) and Theorem~2.12.4]{BHV} and also rules
out rapid decay \cite[\S1]{Cha}.

For \(\operatorname{Out}(F_n)\), \(n\geq3\), our argument supplies
no rapid decay estimate, see \cite[\S1]{Cha}.

\section{Directed colimits and the counterexamples to Baum--Connes}\label{sec:colim}

The following assumption applies throughout this section only.

\begin{assumption}
Let \(G\) be any countable discrete group and \(i=0,1\).
For the family of finite subgroups, trivial complex coefficients
and the \(\ell^1\)-completion, the source of the Davis--L\"uck
assembly map \cite[(0.4)]{BEL} is isomorphic to
\(K_i^G(\underline EG)\) by an isomorphism which identifies this
map with \(\bmu_{G,\C}\colon K_i^G(\underline EG)\to K_i(\ell^1(G))\).
\end{assumption}

Bartels, Echterhoff and L\"uck point out in \cite[\S0.3]{BEL}
that they do not prove this identification. For the reduced
assembly map see \cite{Kra}.

L\"uck and Schick \cite[\S4.E]{LS} recall permanence under directed
colimits. For injectivity their Theorem~8.1 applies since finite
groups are finitely presented. For surjectivity one uses naturality
and strong continuity \cite[Theorem~5.1 and Lemma~5.2]{BEL}.
The assertion about subgroups is due to Bartels, Echterhoff and
L\"uck \cite[Theorem~0.8(i)]{BEL}.

\begin{thm}\label{thm:colimit}
Let \(G=\varinjlim_j G_j\) be a directed colimit of countable
discrete groups with \(G\) countable. The structure maps need
not be injective.
If each \(G_j\) satisfies the Bost conjecture with trivial
coefficients, so does \(G\). If every subgroup of each \(G_j\)
satisfies this conjecture, so does every subgroup of \(G\).
\end{thm}

Since coarse embeddability passes to subgroups,
Theorems~\ref{thm:main} and~\ref{thm:colimit} give the following
consequence. Compare \cite[Theorem~0.9(iii)]{BEL} for colimits
of hyperbolic groups.

\begin{cor}\label{cor:limits}
Suppose \(G\) is countable and is a directed colimit of countable
groups coarsely embeddable into Hilbert space. Then every subgroup
of \(G\) satisfies the Bost conjecture with trivial coefficients.
\end{cor}

L\"uck and Schick \cite[Remark~6.3]{LS} outline an argument for
the Bost conjecture with coefficients for the groups in the
counterexamples to surjectivity. For trivial coefficients our
colimit argument applies to the counterexamples to
injectivity as well.

\begin{cor}\label{cor:counter}
The following groups and all their subgroups satisfy the Bost
conjecture with trivial coefficients.
\begin{enumerate}[beginpenalty=10000]
\item\label{case:surjectivity} The group \(\AtDef{i454}G_{\rm sur}\) of \cite[Theorem~1.1]{OAItrace}.
\item\label{case:prescribed-trace} For every \(0<r<1\), the groups \(\AtDef{i455}G_r\) and
\(\AtDef{i456}\widetilde G_r=G_r*\mathbb Z\) of Yu \cite{YuTrace}.
\item\label{case:injectivity} The torsion-free groups \(\AtDef{i457}G_{\rm inj}\) of
\cite[Theorem~1.1]{OAIinj} and the countable ambient group
of the voltage cover in \cite[Remark~6.6]{LS}.
\end{enumerate}
The same holds for products of these groups with any countable
group coarsely embeddable into Hilbert space and for their subgroups.
\end{cor}
\begin{proof}
In \ref{case:surjectivity} and \ref{case:injectivity} L\"uck and
Schick \cite[proofs of Theorems~6.2 and~6.5 and Remark~6.6]{LS}
express the groups as directed colimits of countable exact groups.
In \ref{case:prescribed-trace} Yu \cite[Proposition~10.2]{YuTrace}
uses groups of finite asymptotic dimension, hence exact groups
\cite{HR,Ozawa,Yu}. Products with a fixed group commute with directed
colimits and finite products preserve coarse embeddability
(Section~\ref{sec:inc}). Now apply Corollary~\ref{cor:limits}.
\end{proof}

\begin{rem}\label{rem:comparison}
Let \(G\) be as in Corollary~\ref{cor:counter}. The comparison map
induced by the left regular representation satisfies
\[
 \AtDef{i458}c_G=\mu_{r,G}(\bmu_{G,\C})^{-1}
 \colon K_i(\ell^1(G))\longrightarrow K_i(C_r^*(G)).
\]
This follows from the first diagram in the introduction, as in
\cite[Theorem~5.12]{LS} and \cite[\S0.6]{BEL}. By L\"uck's trace
theorem \cite{LuckTrace}, the canonical trace is rational on the
image in degree zero. Hence the projections with irrational trace
for \(G_{\rm sur}\) \cite[Theorem~1.1]{OAItrace} and for
\(G_r,\widetilde G_r\) with \(r\) irrational \cite[\S9]{YuTrace}
give classes outside the image. For \(G_{\rm inj}\) the Bost map
sends the class of \cite[Theorem~1.1]{OAIinj} to an element of
infinite order in \(\ker c_G\).
\end{rem}

\section{Directed unions of discrete groups}\label{sec:unions}

Let \(G\) be a discrete group of arbitrary cardinality and fix
an unconditional completion \(\A(G)\). For \(H\leq L\leq G\)
write \(\AtDef{i519}\lambda^\A_{H,L}\colon\A(H)\to\A(L)\)
for extension by zero, using the restricted norms. On the
topological side we use induction
\(\AtDef{i460}\operatorname{ind}_H^L\colon
K_i^H(\underline EH)\to K_i^L(\underline EL)\) for countable
\(H\) and \(L\) \cite[\S\S5--6]{BMP}.
For passage to directed unions see Bartels and L\"uck
\cite[Lemma~3.2 and Proposition~3.4]{BLTrees}. For the
Davis--L\"uck formulation of the Bost conjecture see
\cite[Theorem~0.8(ii)]{BEL}.

\begin{cor}\label{cor:unions}
Suppose every countable subgroup of \(G\) coarsely embeds into
Hilbert space. Then for \(i=0,1\) the map
\[
 \varinjlim_{\substack{H\leq G\\ H\ \text{countable}}}
 K_i^H(\underline EH)\longrightarrow K_i(\A(G)),\qquad
 [H,z]\longmapsto(\lambda^\A_{H,G})_*\amu_{H,\C}(z)
\]
is an isomorphism. In particular this holds for the Bost map of
every discrete exact group.
\end{cor}
\begin{proof}
The Bost maps commute with induction by the cut-off projection
argument in \cite[proof of Corollary~8.8]{Gu}.
As in \cite[proof of Proposition~1.7.7]{Laf}, consider the inclusions
\[
 \ell^1(H)\longleftarrow\AtDef{i520}\A(H)\cap\ell^1(H)\longrightarrow\A(H).
\]
The middle algebra is the completion for the maximum norm, by
truncation. Both maps commute with extension by zero and intertwine
assembly \cite[Proposition~1.7.5]{Laf}. Hence both induce isomorphisms
on \(K\)-theory by Theorem~\ref{thm:main}, so \(\amu_{H,\C}\) also
commutes with induction.

Now take the direct limit in Theorem~\ref{thm:main}. The union
of the \(\A(H)\) contains \(\C G\), so continuity of \(K\)-theory
\cite[\S\S5.2.4 and 8.1.5]{Blackadar} gives the assertion.
For exact \(G\) the hypothesis holds since exactness passes to
subgroups \cite{BO}.
\end{proof}


\bibliographystyle{alphaurl}
\bibliography{\jobname-refs}

\end{document}